\documentclass[11pt,a4paper]{article}
\usepackage[width=154mm,height=241mm,headheight=15pt,headsep=6.2mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,array,fancyhdr,needspace}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle]{hyperref}
\usepackage{bookmark}
\newcommand{\papertitle}{Shellings and flag numbers of balanced subword orders}
\newcommand{\running}{Shellings and flag numbers of balanced subword orders}
\hypersetup{pdfauthor={Zelin Li},pdftitle={\papertitle}}
\allowdisplaybreaks[1]
\newtheoremstyle{statement}{7pt plus 2pt}{6pt plus 2pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\rk}{\rho}
\newcommand{\neut}{\mathsf H}
\newcommand{\up}{\mathsf U}
\newcommand{\dn}{\mathsf D}
\newcommand{\eps}{\varepsilon}
\newcommand{\sub}{\preccurlyeq}
\newcommand{\psub}{\prec}
\newcommand{\res}{\mathcal R}
\newcommand{\fl}[1]{\mathsf{#1}}
\newcommand{\Lang}{\mathcal L}

\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}

\newcommand{\cE}{\mathcal E}

\newcommand{\cP}{\mathcal P}

\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cnt}[2]{|#1|_{#2}}

\newcommand{\ind}{\mathbf 1}

\newcommand{\Des}{\operatorname{Des}}
\newcommand{\type}{\operatorname{type}}

\newcommand{\Cat}{\operatorname{Cat}}
\newcommand{\front}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\wrs}[3]{\href{https://worldresearchstate.com/research/papers/WRS-P#1/v/#2/}{WRS-P#1, v#3}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Shellings and flag numbers\\[.1em]of balanced subword orders\par}
\vspace{.7em}
{\large\href{https://orcid.org/0009-0009-7998-3962}{Zelin Li}\par}
\vspace{.15em}
{\small\itshape School of Mathematical Sciences, South China Normal University\par}
{\small\href{mailto:20232221104@m.scnu.edu.cn}{\texttt{20232221104@m.scnu.edu.cn}}\par}
\end{center}

\begin{list}{}{\leftmargin=1.5em\rightmargin=1.5em}\item[]\small
\textbf{Abstract.}
We order words by subsequence containment with the difference in
multiplicities fixed for each pair of letters. A single shelling
of each interval preserves the first completion of every surviving
face in all sublanguages satisfying refinement and a two-step
insertion test. These include arbitrary interleavings of Dyck words
and neutral letters.

Composing leftmost embeddings splits each flag $h$-number into
nonnegative contributions indexed by occurrences of the bottom
word. Under an insertion test at every occurrence, reading sets of
positions surjects on the relative integral top homology for each
occurrence. We filter the kernel by the positions at which greedy
matching fails. In positive dimension the entire sequence of maps
is equivalent to projections of wedges of spheres, compatibly with
inclusions of languages.

We characterize equality in a sharp bound for one contribution
and determine the shortest witnesses. For interleaved Dyck words, inserting a common interleaved Dyck
block at the start or just after a position of the chosen occurrence
preserves the filtration. After an explicit shift,
flag $h$-numbers and total kernel ranks have nonnegative integer
coefficients in the binomial basis. We determine the degrees of flag $f$-numbers and bound
those of flag $h$-numbers.
\end{list}
\begin{list}{}{\leftmargin=1.5em\rightmargin=1.5em}\item[]\small
\end{list}

\section{Introduction}\label{sec:intro}

A word can occur many times in another word. This distinction between
words and their occurrences matters even for very short chains.
Consider the two chains
\[
 \fl{H}<\fl{UDH}<\fl{HUDH},\qquad
 \fl{H}<\fl{HH}<\fl{HUDH}.
\]
Here $U,D$ are a rise and a fall, and $H$ is a level step. Take the
leftmost occurrence at each inclusion, starting at the top. In the
first chain the bottom letter is the last letter of the top word.
In the second it is the first. Changing just the middle word has
moved the bottom embedding. The middle words even have different
lengths. A shelling on sets of positions has to overcome both
effects to give a shelling on words.

Which cycles survive when we read positions as words? For large
Schröder paths He \cite[Theorem~3 and Appendix~A]{HeS} shells
position sets over a fixed occurrence and proves reduced rational homology
concentration and the Möbius sign rule for words. Li
\cite[Theorem~1.1]{LiD} shells the binary Dyck word intervals.
Here we order chains of words so that the first maximal chain
completing a face preserves its bottom occurrence. This lets us
answer the question separately for each occurrence, even after
selecting ranks. The same decomposition explains which counts
are preserved when we insert a common block in the two endpoints.

\subsection{The word order}
Write $X\sub Y$ when $X$ is a subsequence of $Y$, with equality
of matched letters and arbitrary gaps. We allow the empty word
$\eps$. Our alphabet has pairs $\up_i,\dn_i$ and single letters
$\neut_j$ for nonnegative integer indices. Only finitely many occur in
a given interval. The two letters of a pair have one \emph{type},
and each neutral letter has its own type. Write $\cnt{X}{a}$ for
the multiplicity of $a$ in $X$. Set
\[
 \delta_i(X)=\cnt{X}{\up_i}-\cnt{X}{\dn_i},\qquad
 \rk(X)=\sum_i\cnt{X}{\up_i}+\sum_j\cnt{X}{\neut_j}.
\]
A \emph{fibre} consists of all words with a given vector $\delta$.
A strict inclusion in a fibre increases $\rk$. A step of rank one
adds a neutral letter or the two letters of a pair, in either order
and possibly separated. In a full fibre any such step is allowed.

Our main example is the language $\cD$ of \emph{interleaved Dyck
words}. These have $\delta=0$, with $\delta_i\ge0$ on every prefix
for every $i$. We use $U,D$ and $V,W$ for two pairs in examples.
The word $\fl{UVDW}$ belongs to $\cD$. The two pairs cross. With no
neutral letters this is the shuffle of one-pair Dyck languages on
disjoint alphabets, studied in formal language theory
\cite[p.~22]{Jantzen}. See also \cite[\S2.4]{Okubo}.
We order the resulting words themselves. For example,
$\fl{UDH}$ and $\fl{UHD}$ have the same projections to their two
types and are distinct elements below $\fl{UDHUD}$.

With one pair and one neutral letter we obtain the large Schröder
pattern poset of Cioni and Ferrari \cite{CF}. Replacing their
horizontal step of length two by a step of length one gives the
same order on ordinary Motzkin paths, with the literal pattern
convention of \cite{BBCF}. Horizontal steps on the ground are
allowed. Both orders have rank $\#U+\#H$.

\subsection{Two steps suffice}
For a language $\Lang$ in a fibre, take the induced order. The
\emph{leftmost embedding} matches each successive letter to the
first available equal letter after the preceding match. We use
the following two conditions.

\begin{description}
\item[(R)] If $X\psub Z$ in $\Lang$, there is $Y$ in $\Lang$ with
$X\psub Y\sub Z$ and $\rk(Y)=\rk(X)+1$.
\item[($\mathrm E_0$)] Given $X\psub Z$ in $\Lang$ with
$\rk(Z)=\rk(X)+2$, mark the leftmost occurrence of $X$ in $Z$.
Add to it either one unmarked neutral letter or an unmarked pair
of one type.
For a pair require that its rise be the first unmarked rise of
its type \emph{or} its fall the last unmarked fall of its type.
Every word obtained in this way must belong to $\Lang$.
\end{description}
We call such additions \emph{extreme}. We call a language in a
fibre satisfying (R) and $(\mathrm E_0)$ \emph{admissible}. The
test uses just the two endpoints. The occurrence in it can differ
from the one obtained through a specified intermediate word.
This distinction matters in the proof and makes the test less
restrictive (Example~\ref{ex:five}).

For comparable endpoints $A,B$, a face is a chain in the open
interval, possibly empty. The faces form its order complex, with
facets the maximal faces. We use \emph{pure shelling} throughout.
All facets have the same size, and for each earlier facet $C$ and
later facet $D$ there is a facet before $D$ meeting $D$ in
$D\setminus\{x\}$ for some $x\in D\setminus C$. Such a deletion
gives an \emph{old ridge} of $D$. The restriction face $\res(D)$
consists of the vertices of $D$ whose deletions give old ridges.

\begin{theorem}[Common shelling]\label{thm:common}
Fix $A\sub B$ in one fibre. There is a shelling of the full fibre
interval that restricts to a shelling on every admissible language
containing $A,B$. Each surviving facet has its original restriction
face. In fact, a facet survives if and only if all vertices of its
restriction face survive.

The first completion of any surviving face is unchanged. An
intersection of a nonempty family of admissible languages is
admissible. The language $\cD$ is admissible.
\end{theorem}

The order here is chosen for
each pair of endpoints. Section~\ref{sec:normal}
gives the rule for a restriction face. Once the successive embeddings
and their history are known, it uses at most three comparisons per
rank, with no membership tests in $\Lang$. The conclusion about
induced complexes is the equal-dimensional case of the criterion of
Björner and Wachs \cite[Theorem~10.1]{BWII}. The work lies in
constructing the ambient order and verifying the criterion from (R)
and $(\mathrm E_0)$.

Put $r=\rk(B)-\rk(A)$ and $[n]=\{1,\ldots,n\}$, with $[0]=\varnothing$.
For $r\ge1$ and $S\subseteq[r-1]$, let $f_S$ count faces with set of
relative ranks $S$, where the relative rank of $X$ is $\rk(X)-\rk(A)$.
Thus $f_\varnothing=1$. The flag $h$-numbers and our Möbius convention
are
\begin{equation}\label{eq:flags}
 h_S=\sum_{T\subseteq S}(-1)^{|S|-|T|} f_T,\qquad
 \mu(A,A)=1,\qquad
 \mu(A,B)=-\sum_{A\sub X\psub B}\mu(A,X)\quad(A\ne B).
\end{equation}

\begin{corollary}\label{cor:sign}
For an admissible language, $h_S$ counts facets whose restriction
face has rank set $S$. In particular,
$h_{[r-1]}=(-1)^r\mu(A,B)\ge0$. For $r\ge2$ the open interval has
the homotopy type of a wedge of $|\mu(A,B)|$ spheres of dimension $r-2$.
\end{corollary}

An empty wedge is a point. When $r=2$ the number of points is
$1+|\mu|$. The value $\mu$ may vanish, as in $[\eps,\fl{HH}]$.
When $r=0$ or $1$ the unique facet is empty.

\subsection{What survives when positions are read as words?}\label{sec:summarycap}
For a face $F$, include the two endpoints and compose the leftmost
embeddings along the resulting chain. Write $e(F)$ for the set of
positions in $B$ occupied by $A$. This is the \emph{mark} of $F$.
Thus $e(\varnothing)$ is the direct leftmost occurrence. For any
occurrence $E$ of $A$ in $B$, let $f_S(E)$ count the faces of ranks
$S$ marked $E$. Define $h_S(E)$ by the same alternating sum as in
\eqref{eq:flags}. Then $h_S=\sum_E h_S(E)$. In the opening example,
$\fl{HUD}$ is a third middle word. Positions $1$ and $4$ therefore
contribute $2-1=1$ and $1-0=1$, respectively, to $h_{\{1\}}$.

Here is the role of first completion. If $D$ is the first facet
containing $F$, then $e(D)=e(F)$ (Proposition~\ref{prop:mark}).
Thus each interval of the shelling partition carries just one
mark, and $h_S(E)$ counts the facets with mark $E$ and
restriction ranks $S$. This uses only (R) and $(\mathrm E_0)$.

\front{A second insertion test}
Let $(\mathrm E_*)$ require every extreme addition at \emph{every}
occurrence of $X$ in $Z$, for all $X\psub Z$ in $\Lang$, with no
bound on the rank difference. This implies both earlier tests,
since a nonempty difference always admits an extreme addition.
It holds for $\cD$. We need it to work above a specified set of
positions, where we cannot replace the bottom by its leftmost copy.
Even the numerical comparison with legal positions can fail under
the two earlier tests alone (Example~\ref{ex:five}).

Fix $S\ne\varnothing$, $d=|S|-1$ and $T=[|B|]$. Select the ranks
$\rk(A)+S$ throughout. Let $P_E$ be the order complex of sets
$E\subsetneq X\subsetneq T$ whose reading $B[X]$ lies in $\Lang$.
Let $K_{\le E}$ and $K_{<E}$ consist of word faces with marks
respectively $\le E$ and $<E$ in componentwise order. Deleting a
vertex can only move a mark to the left. Reading a chain above $E$
has the same effect on $E$, so we have the map
\[
  P_E \xrightarrow{\ \mathrm{read}\ } K_{\le E}
      \xrightarrow{\ \mathrm{collapse}\ } Y_E=K_{\le E}/K_{<E}.
\]
For the least mark omit the collapse. In the opening example
over $E=\{4\}$, the two position vertices $234$ and $14$ read
$\fl{UDH}$ and $\fl{HH}$. Only the first has mark $E$.
Here and below, strings of digits denote sets of positions. The difference $[234]-[14]$ therefore lifts the relative class
$[\fl{UDH}]$. Lifting each face separately would miss the
subtraction that makes the lift a cycle.

\begin{trivlist}\item[]\itshape
\textbf{\upshape Integral and homotopy comparison
(Theorem~\ref{thm:lift}, Remark~\ref{rem:splits} and Theorem~\ref{thm:pinch}).}
Assume $(\mathrm E_*)$. For fixed $A,B,E,S$, reading induces a
split surjection of free abelian groups
\[
 \widetilde H_d(P_E;\ZZ)\longrightarrow
 \widetilde H_d(Y_E;\ZZ)\cong\ZZ^{\,h_S(E)}.
\]
Process $X=E$ and the selected legal sets above it in order of rank,
then lexicographically by position tuple. The kernel has one
successive quotient per step, of rank
$w(E,X)Q_{K_X}(X,T)$. For $d\ge1$ the map of spaces factors in
this same order. In the based homotopy category each step projects
a wedge of $d$-spheres onto a subwedge, dropping that many spheres.
One can choose the splittings and, for $d\ge1$, the equivalences
simultaneously so that inclusions of languages give inclusions of
summands.
\end{trivlist}

The first factor counts the contribution of $E$ below $X$,
with $w(E,E)=1$. The second counts homology facets above $X$
among chains that hit a position spoiling leftmost matching
(Section~\ref{sec:pivot}). Formula~\eqref{eq:pieces} identifies
the groups themselves. In dimension one the result requires
control of loops through vertex identifications. In dimension zero
only the homology statement holds in general.

\subsection{A sharp bound for one occurrence}
A set of positions is \emph{balanced} if its reading has
the same final balances as $B$. Its rank is the rank of the reading.
For the next bound we count \emph{all} balanced sets, including
those whose readings may lie outside the language. In contrast
to the source $P_E$ of the integral comparison, this larger
position complex depends only on $B,E,S$. The bound needs
only admissibility.

Write $\Des(\sigma)$ for the descent set of a permutation and put
\begin{equation}\label{eq:cap}
    C_r(S)=\#\{(\sigma,\tau)\in\mathfrak S_r^2:
                  \Des(\sigma)\cup\Des(\tau)=S\}.
\end{equation}
This is the classical flag number of the Segre square of the Boolean
lattice \cite[Theorem~3.1]{StanSegre}, \cite[Theorem~2.4]{LiSunB}.
In particular $C_3(\{1,2\})=19$.

\begin{theorem}[One occurrence]\label{thm:cap}
For every admissible language and $S\subseteq[r-1]$, $r\ge1$,
\[
                 0\le h_S(E)\le C_r(S).
\]
The contribution $h_S(E)$ is nondecreasing under enlargement of the language through
admissible languages. One binary Dyck interval with one distinguished
occurrence attains the upper bound for all $S$ at once.

For any \emph{one} nonempty $S$, equality at the upper bound is
equivalent to the following two conditions.
\begin{enumerate}
\item All letters outside $E$ belong to a single paired type.
\item For every balanced $X\supseteq E$ of relative rank in
$\{0\}\cup S$, the word read on $X$ belongs to the language and
$X$ is its leftmost occurrence in $B$.
\end{enumerate}
\end{theorem}

For a fixed Dyck occurrence, He's shelling of the legal
\emph{position} interval \cite[Appendix~B]{HeD} already bounds
its flag number by $C_r(S)$. Its old ridges are the decreases in
either row of inserted positions. Here we must also compare with
the marked \emph{word} count. Distinct position chains may read
the same face or give an earlier mark. Two triangular matrices
in Section~\ref{sec:matrices} separate these losses.

\begin{theorem}[Shortest witnesses in $\cD$]\label{thm:min}
Fix $r\ge2$ and $\varnothing\ne S\subseteq[r-1]$. Among triples
$(A,B,E)$ attaining the upper bound in Theorem~\ref{thm:cap}, the
least possible rank of $A$ with one paired type is $r$, even if
neutral letters are allowed. With only that pair and no neutrals, the shortest triples
are parametrized by Dyck words of semilength $r-\max S$.

With at least two paired types the least possible rank is
\begin{equation}\label{eq:min}
 r-\lfloor M/2\rfloor,\qquad
 M=\max_{a,b}\{\min(r,b+1)-a\},
\end{equation}
where $a<b$ run through consecutive members of $\{0,r\}\cup S$.
Two pairs of letters suffice, without neutrals.
\end{theorem}

For instance $S=\{r-1\}$ gives $\lceil r/2\rceil$ in the second
case. Only the omitted letters must have a common type. Retained
letters of another paired type can separate them at a lower cost
in rank. The result concerns the contribution of one occurrence.
The extremum for the sum over all occurrences is a different problem.

\subsection{One insertion, two expansions}
Prepend $\fl{UD}$ to both words in the opening example and
retain both new letters at every level. The lift
$[234]-[14]$ becomes $[12456]-[1236]$, now over $E'=126$.
Deleting the common block recovers both the lift and its relative
image. More generally, for endpoints in $\cD$, inserting a block
$W\in\cD$ just after a marked letter or at the start preserves the restriction ranks of a facet
and transports the entire filtered comparison
(Lemmas~\ref{lem:insert} and~\ref{lem:commute}). At cuts aligned
in both endpoints, the same series expansion applies to two counts with different weights. We count
the surviving classes by $h_S(E)$ and the lost ones by the kernel
rank. Theorem~\ref{thm:lossseries} gives the latter expansion.

For example, take $W=\fl{UVDWH}$ and
$[W^t,W^{t+1}]$ for $t\ge0$. The open interval is a connected graph
with
\[
       6+15t\ \text{vertices},\qquad 6+20t\ \text{edges},\qquad
       1+5t\ \text{independent cycles}.
\]
The product of the three projected intervals would give a Boolean
lattice for every $t$. In the actual word interval we can even
choose which maximal chain comes first in a recursive atom
ordering. This works whenever each type increases by at most
one unit of rank (Theorem~\ref{thm:twolevels}).
Section~\ref{sec:windows} explains the factor
$5$ and its analogue for any number of types. At two extra copies
the interleaving itself matters. For $W=\fl{UVDW}$ the Möbius
number of $[W^t,W^{t+2}]$ exceeds that for $W=\fl{UDVW}$ by
$8t$. The effect reverses for a mixed difference in the two
prefix bounds (Theorem~\ref{thm:joint} and Section~\ref{sec:crossing}).

Let $W\in\cD$ be nonempty and primitive, so that no nonidentity
cyclic shift fixes $W$. For fixed words $P,Q,R,V$ with $PQ,RV\in\cD$
and a fixed integer $e\ge0$, put
\begin{equation}\label{eq:window}
   A_t=P W^t Q,\qquad B_t=R W^{t+e}V,\qquad t\in\NN=\{0,1,\ldots\}.
\end{equation}
The individual ends need not be balanced. Assume
$r=\rk(B_t)-\rk(A_t)>0$. Write $L=|W|$ and
\begin{equation}\label{eq:threshold}
 K=\max(0,|B_t|-|A_t|),\qquad J=K+|R|+|V|,\qquad s=J+1.
\end{equation}
Unless a relaxation is specified, $h_S(t),f_S(t)$ denote the
flag numbers in $\cD$. We set both to zero
when $A_t\not\sub B_t$, even for the empty rank set.

\begin{theorem}[Restriction faces under repetition]\label{thm:series}
For each $S\subseteq[r-1]$ there are nonnegative integers
$c_{S,j,b}$ such that
\begin{equation}\label{eq:series}
 \sum_{t\ge0} h_S(t)z^t
   =\sum_{j=0}^{J}\ \sum_{b=0}^{1+\lfloor K/L\rfloor}
             c_{S,j,b}\,\frac{z^j}{(1-z)^b}.
\end{equation}
Here $c_{S,j,b}$ counts maximal chains at $t=j$ with restriction
ranks exactly $S$, no free column and exactly $b$ good cuts
as defined in Section~\ref{sec:windows}. In particular both $h_S(s+x)$
and $f_S(s+x)$ have nonnegative integer coefficients in the basis
$\binom{x}{k}$. For pure powers $[W^t,W^{t+e}]$, if the last
letter of $W$ occurs just once in it, the expansion in
$\binom{t}{k}$ holds from $t=0$, with $k\le e$.
\end{theorem}

The effective degree bound may be far smaller than $K/L$.
The \emph{capacity} is the number of extra copies one can fit in
the lower word while keeping the same upper bound. It is determined at a
single parameter value by
\begin{equation}\label{eq:d}
             d=\max\{k\ge0:A_{s+k}\sub B_s\}.
\end{equation}
We use $d$ only if $A_s\sub B_s$. It can be computed from two
minimum offsets at the ends, without forming these long words.
For a set $S$ let $g(S)$ be the largest distance between successive
members of $\{0,r\}\cup S$. Set $m=2$ if $W$ contains a rise, and
$m=1$ otherwise.

\begin{theorem}[Degree and rigidity]\label{thm:degrees}
Comparability is constant for $t\ge s$. Suppose $A_s\sub B_s$.
For $\rk(W)\ge2$ the exact degree of $f_S(s+x)$ is
\begin{equation}\label{eq:degree}
              c(S)=\min\{d,\,m(r-g(S))\}.
\end{equation}
This is an upper bound for the degree of $h_S(s+x)$.
For $\rk(W)\ge2$ the size of the closed interval has degree $d$.

The two periods of rank one have separate formulas
(Proposition~\ref{prop:unit}). The degree statements include
$S=\varnothing$.

In every case, if the size has degree zero, all closed intervals
from $s$ on are isomorphic. Otherwise their sizes strictly
increase at each step from $s$ on.
\end{theorem}

All degree statements concern polynomials in the repetition
parameter, with degree $-\infty$ for zero. For instance $W=\fl{UD}$, $e=3$ and empty ends give
a quadratic size but a cubic number of maximal chains. The bound
for $h$ can be strict even for a full rank set. We return to this
distinction in Section~\ref{sec:degree}. Two different periods
of the same rank reduce to the primitive case or give eventually
incomparable endpoints (Appendix~\ref{sec:two}).

\subsection{Prior work and scope}\label{sec:prior}
In ordinary subword order, where every letter is neutral, Björner
proved dual CL-shellability and gave a normal-embedding formula
for the Möbius function \cite{Bjorner,Sundaram,McNS}. There is
no deletion of a lone rise in a fibre. Even restricting ordinary
subword order by length cannot impose balance. For instance
$\fl{H}$ and $\fl{U}$ both occur in $\fl{UHD}$ but only the
first belongs to $\cD$. Greene's posets of shuffles use deletions
from one alphabet and insertions from another \cite[\S2]{SimStan}.
An equal-rank product construction \cite{BjornerWelker,LiSun}
also loses the interleaving of distinct types.

In the Dyck pattern poset \cite{BBF}, Smith \cite[\S7]{Smith}
observed the apparent alternation of Möbius signs.
Bernini, Cervetti, Ferrari and Steingrímsson
\cite[\S4, Conjecture~2]{BCFS} conjectured the weak sign rule
and suggested shellability. He proved concentration of reduced rational
homology and the sign rule for Dyck intervals
\cite[Theorem~4]{HeD} and for all large Schröder intervals
\cite[Theorem~3]{HeS}. The proofs shell position sets above
fixed occurrences \cite[Appendix~B]{HeD},
\cite[Appendix~A.3]{HeS} and pass to words by homological
arguments. This already gives rational Cohen--Macaulayness by
taking links, which are joins of smaller open intervals, and hence
nonnegative flag $h$-numbers by rank selection. The homological
argument also adapts to integer coefficients for the total
comparison (Appendix~\ref{sec:ramsey}). The refinement here
concerns the individual occurrences and the maps between spaces.

The question here is how to order the word chains themselves.
Smith \cite[Theorem~57(a)]{Smith} gives sufficient conditions
involving compatible recursive atom orderings on auxiliary posets.
Shelling each position interval separately does not supply such
orders. Even for the Dyck order the closedness assumption in
part (b) fails \cite[Example~26]{Smith}. For a counterexample to a
more general transfer conjecture from 2017, see \cite[Theorem~1]{HeCounter}.

He \cite[\S1, Theorem~2 and Corollary~1]{HeS} uses successive
leftmost embeddings and a gap test to count chains.
Our proof builds on the history, projection and normal completion
in Li's binary shelling \cite[\S\S2--3]{LiD}. In that proof
two gaps determine an inserted word. One neutral letter destroys
this property (Example~\ref{ex:tie}). We order the two possibilities
within a gap and use the record of earlier matches to order the
types. This gives a comparison across variable lengths and a
common first completion for all surviving faces.

For the endpoints $U(UD)^tD$ and $U(UD)^{t+r}D$, Li
\cite[Theorem~1.2 and Lemma~4.1]{LiD} deleted empty columns to
obtain positive binomial expansions. The same positivity from zero
follows here as well. The factorial lower bounds in that paper
use an additional construction.
Finite end patterns with variable runs and a largest-gap degree
bound also occur in \cite[Lemma~7.4 and Proposition~8.1]{LiD}.
Here cuts aligned in both endpoints give reversible operations
preserving the mark up to insertion and the exact restriction
ranks. We obtain a uniform shift, sharp degrees for $f$ and a
criterion for stabilization up to isomorphism.
The mixed differences of the losses on a fixed occurrence are
also nonnegative, with an expansion of the same form after
summation (Theorem~\ref{thm:lossseries}). Qualitative eventual
polynomiality alone is accessible by first-order logic
\cite[Theorem~V.8]{CDL}, as discussed in Section~\ref{sec:scope}.

Our degrees concern fixed ends and period. For the maximum size
over \emph{all} Dyck endpoints He \cite[Theorem~1]{HeGrowth}
gave the asymptotic leading term. Li
\cite[Theorems~1.3--1.6]{LiD} treated the rank-three extremum
for $|\mu|$ and its equality cases, eventual polynomiality of
maximum size and the structure of its extremizers.

\front{Proofs}
Sections~\ref{sec:order} and~\ref{sec:normal} construct the
shelling. Section~\ref{sec:cap} reads it one occurrence at a
time. For the periodic application one can go directly from
the comparison in Sections~\ref{sec:lift} and~\ref{sec:pinch} to
Sections~\ref{sec:windows}--\ref{sec:unit}. The equality problem
in Sections~\ref{sec:equality} and~\ref{sec:short} is independent
of this application. The appendices after the references include
the auxiliary proofs and further applications.

\section{Ordering chains of words}\label{sec:order}

We work first in the full fibre. The only demand on a new pair
of letters is that they have the same type. This separates the
ordering problem from the prefix inequalities. It will also explain
why testing for an old ridge requires no height computation.

The construction extends the binary order of Li
\cite[Lemmas~2.1--2.2, 3.1--3.3 and Proposition~3.4]{LiD}.
We retain the interlacing of position sets with ratings, including
the ties at the running maximum, the projection argument, alignment
and the use of normal completions to test old ridges. Successive
leftmost lifts and the gap test for greedy matching occur also in
He \cite[\S1]{HeS}. We give the details here because a step can
now have either length, a history must order several types, and
two gap indices alone no longer determine the inserted word.

\subsection{Lifting a chain}
Fix $A\sub B$ in one fibre. Write $B[E]$ for the subword at a
set $E\subseteq[|B|]$ of positions, read in increasing order.
For any embedding of $A$ in $B$, the unused rises and falls of
each type are equinumerous. They can be paired arbitrarily.
Adding one pair or one unused neutral at a time proves (R) in the
full fibre. In any admissible language (R) gives a refinement
of every chain to one with all ranks.

Write a facet with its endpoints as
$C=(X_0=A,X_1,\ldots,X_r=B)$. Its \emph{lift} is the nested sequence
\[
       E_0\subset E_1\subset\cdots\subset E_r=[|B|].
\]
Starting at the top, take $E_i$ to be the leftmost occurrence
of $X_i$ inside $E_{i+1}$. At step $i$, from rank $i$ to rank
$i+1$, write $u_i,d_i$ for the positions of the added rise and fall,
or set $u_i=d_i$ equal to the added neutral position.
The letter at position $p$ of $B$ is $B_p$. Define the gap
\[
                  g_E(p)=|\{q\in E:q<p\}|.
\]
Call $p\notin E$ \emph{active at $E$} if the first position of $E$
to its right exists and carries $B_p$. In particular no position
after $\max E$ is active, and none is active at the empty set.

\begin{lemma}\label{lem:greedy}
For $E\subseteq T$, the occurrence $E$ of $B[E]$ in $T$ is
leftmost if and only if no position of $T\setminus E$ is active
at $E$. Its ordered list of positions is then componentwise at
most that of any other occurrence in $T$.
\end{lemma}
\begin{proof}
An active position can replace the next match. Conversely, the
first match differing from greedy skips such a position.
The componentwise comparison follows by induction on the matches.
\end{proof}

\subsection{Priorities}
Assign distinct codes to letters, for definiteness
\[
 c(\dn_j)=4j,\qquad c(\up_j)=4j+1,\qquad c(\neut_j)=4j+2 .
\]
Thus $\lfloor c/2\rfloor$ is a type number. A label is a pair
$(h,c(B_p))$, ordered lexicographically, or a least symbol
$\bot$. The label remembers the \emph{letter}, including its sign.
For $p\notin E_i$ put
\[
 a_i(p)=\max\{(h,c(B_p)):0\le h\le i,\ p\text{ is active at }E_h\}.
\]
Every empty maximum of labels means $\bot$. The record before
step $i$ is
\[
        H_i=\max_{0\le j<i}\max\{a_j(u_j),a_j(d_j)\}.
\]
An added position is inactive just before it is added, by
Lemma~\ref{lem:greedy}. It may have been active much earlier.

A candidate step $(u,d)$ at $E_i$ uses new positions outside
$E_i$ in the required roles, with $u=d$ for a neutral. Put
\begin{equation}\label{eq:retain}
 M=\max\{a_i(u),a_i(d)\},\qquad
 T=\begin{cases}M& M\ge H_i,\\ \bot& M<H_i,\end{cases}
 \qquad Q=\max\{H_i,M\}.
\end{equation}
The type order for $Q$ lists the type of its letter first, then
the other types by increasing number. If $Q=\bot$, use increasing
numbers throughout. Write $\pi_Q$ for the position of a type in
this list. When the score $T$ ties at fixed history, $Q$ ties
as well, since $Q=\max\{H_i,T\}$.

Compare candidates by the following five entries, in this order.
\begin{center}\small
\begin{tabular}{@{}lllll@{}}
\toprule
Retained label & Type priority & Rise gap & Fall gap & Reverse order\\
\midrule
$T$ & $\pi_Q(\type(B_u))$ & $g_{E_i}(u)$ & $g_{E_i}(d)$ & $\ind_{d<u}$\\
larger & smaller & smaller & larger & smaller\\
\bottomrule
\end{tabular}
\end{center}
The last row gives preference. For a neutral, the two gaps agree.
Write $R_i$ for the rating of the actual step. Order the chains
lexicographically by the interlaced list
\begin{equation}\label{eq:order}
                E_0,\ R_0,\ E_1,\ R_1,\ \ldots,\ R_{r-1},\ E_r .
\end{equation}
For position sets, smaller cardinality comes first, followed by
lexicographic order on increasing lists. This gives a total order
since the position sets recover the entire chain of words.
For any fixed history, tied ratings give the same next word.
Indeed the type prescribes the letters, the gaps locate them in
the word, and the last entry resolves their order in a common gap.

\begin{example}[A tie in both gaps]\label{ex:tie}
Take $B=\fl{UUDUDHD}$ and the chain
$\fl{UHD},\fl{UDUHD},B$. Its lift starts at $\{1,6,7\}$ and
adds $(4,3)$. The alternative $(2,3)$ gives $\fl{UUDHD}$.
Both additions have gaps $(1,1)$ and score $\bot$. The last
entry favours $(2,3)$. The two-gap argument of
\cite[Lemma~3.2]{LiD} uses the binary alphabet.
\end{example}

\subsection{Changing one word}
At $i+1<r$ a \emph{trial} chooses a candidate step $(u,d)$ from
$E_{i+2}\setminus E_i$. Rate it at the unchanged history through $i$.
The remaining positions form a step as well. Call the trial
\emph{improving} if its rating is strictly preferred to $R_i$.
Changing the word at rank $i+1$ to $B[Z]$, with
$Z=E_i\cup\{u,d\}$, requires recomputing the lift.

\begin{lemma}[Projection]\label{lem:project}
An improving trial gives an earlier word chain differing at precisely
rank $i+1$.
\end{lemma}

\begin{proof}
Denote the new lift by $E'_h$. It agrees with the old one down
through $E_{i+2}$. Let $\phi$ map $Z$ in order onto $E'_{i+1}$.
It preserves letters and moves each position weakly left. The
leftmost embedding one level lower gives, componentwise,
\[
                  E'_i \ \le\ \phi(E_i)\ \le\ E_i.
\]
All three sets have size $|X_i|$. There is no comparison here of
the lengths of the old and new middle words.

Whenever two word chains agree through rank $h$, the increasing
bijection between their rank-$h$ occurrences carries every lower
position set to its counterpart. In fact, the relative indices at
each lower inclusion are determined by the two successive words.
For positions in that occurrence, all activities at lower levels,
gaps, labels and orders are therefore transported. Computing the
ratings through step $h-1$ needs the history of these positions
alone, so no activity outside the occurrence enters the comparison.

If $E'_i\ne E_i$, all lower positions also moved weakly left.
At the lowest changed level $h\le i$ the set $E'_h$ is earlier.
The preceding entries in \eqref{eq:order}, including $R_{h-1}$
when $h>0$, agree by the preceding observation. If $E'_i=E_i$,
the displayed inequalities give $\phi(E_i)=E_i$. Now $\phi$
carries all lower sets and the trial positions to the recomputed
lift. Earlier entries agree and $R'_i$ is the improved trial rating.
Both alternatives give strict precedence. Since a word chain
has only one lift, the middle word changed.
\end{proof}

In the opening example the trial adds position $1$ to $\{4\}$.
The letter there is active. After changing $\fl{UDH}$ to $\fl{HH}$,
the new bottom position is $1$, and the actual added position is
$4$, with score $\bot$. The earlier bottom occurrence already
decides the comparison. Thus it is important to rate the trial
\emph{before} recomputing the lift.

\section{The first completion of a face}\label{sec:normal}

Prescribe a face and the two endpoints. Call their ranks fixed. A
completion is \emph{normal} if there is no improving trial at an
unfixed rank. The first completion is normal by
Lemma~\ref{lem:project}. To prove uniqueness we show that on a
stretch without fixed interior ranks the first step has the best
rating available in the \emph{whole} stretch. The proof has three
parts. Greedy alignment freezes the labels. The record then orders
the types. Within one type we track gaps at two successive levels.

Fix a normal completion and $s<t$ with no fixed rank strictly
between them. Here $s$ may itself be unfixed. A position is
\emph{pending} if it belongs to $E_t\setminus E_s$.

\begin{lemma}[Alignment]\label{lem:alignment}
For $s\le i\le t$, $E_i$ is leftmost in $E_t$. A pending position
$p$ used at step $j$ satisfies $a_i(p)=a_s(p)$ for $s\le i\le j$.
\end{lemma}
\begin{proof}
Suppose $j$ is the first step of the stretch taking a position $p$
whose label has level at least $s$. It cannot have been active at
$E_j$, so $j>s$ and its label was already present at $E_{j-1}$.
All positions added at earlier steps, including those before the
stretch, had smaller labels at addition. We can use $p$ at step
$j-1$, taking a mate of its type if needed from
$E_{j+1}\setminus E_{j-1}$. This beats the record and strictly
improves the rating at the unfixed rank $j$, a contradiction.
Thus no pending position is active at any level in the stretch
before it is used. Apply Lemma~\ref{lem:greedy}.
\end{proof}

\begin{lemma}[Order of types]\label{lem:types}
Set
\[
      P_*=\max_{p\in E_t\setminus E_s}a_s(p),\qquad
      Q_*=\max(H_s,P_*).
\]
Every step $s,\ldots,t-1$ has updated record $Q_*$. The types
appear in order for $Q_*$. If $P_*\ne\bot$ and $P_*\ge H_s$,
the steps of nonempty score are a nonempty initial segment,
each of score $P_*$. Otherwise every score is $\bot$.
\end{lemma}
\begin{proof}
By alignment, the labels in the maximum are fixed until used.
In the first case, if step $j>s$ takes a position labelled $P_*$,
try it one step earlier. Its score would be $P_*$, even if the
record already equals $P_*$. Normality forces the actual preceding
step to have that score. This proves the initial segment assertion.
After this segment the record is $P_*$ and the remaining labels
are smaller. In the other case the initial record dominates all
labels, or all labels are empty. In either case the record after
the first and every subsequent step is $Q_*$.

A nonempty score singles out the first type. An adjacent inversion
of the type order must therefore start with an empty score.
Interchanging the two steps preserves the empty score at the
first step and improves the type. This contradicts normality.
\end{proof}

For example, suppose $P_*$ names a fall of type $k$, equals the
incoming record, and occurs on three pending positions. The first
three steps must use these falls. Any further steps of type $k$
come next, now with empty score. The remaining types follow in
their original numerical order with $k$ omitted. This is why the
equality case of \eqref{eq:retain} and the type order for an
\emph{updated} record are both useful.

\begin{example}[Why the priority depends on the record]\label{ex:fixed}
Keep the rest of the rule but fix a single type order, say $UD$
before $VW$. Between $\fl{VW}$ and $\fl{VWVVWVWWUD}$ take the
two facets with internal words
\[
\begin{array}{c@{\quad}lll}
 C&\fl{VVWW}&\fl{VWVVWW}&\fl{VWVVWWUD}\\
 D&\fl{VVWW}&\fl{VWVWVW}&\fl{VWVWVWUD}.
\end{array}
\]
Both lifts start with $\{1,5\}$ and $\{1,3,5,7\}$. Position $2$
is the only pending position carrying an earlier label.
Adding $(4,2)$ beats $(6,2)$ by rise gap, so $C$ precedes $D$.
Keep their common word. To change just the next word of $D$ one
must use $\fl{VVWWUD}$, losing the score at position $2$. To
change just the last internal word one must use $\fl{VWVVWVWW}$.
Indeed the only $UD$ is terminal, and keeping or omitting it
forces the other letters in each alternative. Both competing steps
in the latter change score $\bot$, so fixed priority again favours
$D$. This violates the shelling condition, even in $\cD$. With
our rule, the record promotes $VW$ and the latter change works.
\end{example}

\begin{lemma}[First step]\label{lem:best}
No candidate formed from $E_t\setminus E_s$ has better rating
at $s$ than the actual first step.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:types} no candidate can improve the score.
For an equal score its updated record is $Q_*$. Every available
type occurs on the stretch, so it cannot improve the type either.
Take a candidate $(u,d)$ tying in both entries.

\emph{Gaps.}
First suppose we have a pair. Let $u=u_j$. All steps $s$ through
$j$ have this same type by Lemma~\ref{lem:types}. For $s\le i<j$,
try $(u_{i+1},d_i)$ at step $i$. Its first two entries agree
with the actual ones. To see this, if the actual score is empty,
no remaining label can now give a nonempty score. If it is
nonempty and $P_*$ names a fall, we kept that fall. If $P_*$
names a rise, the tie at $s$ requires $a_s(u)=P_*$. Thus every
step up to $j$ uses a rise with that label, including step $i+1$.
This proves the assertion in all cases.

Normality now requires $g_{E_i}(u_i)\le g_{E_i}(u_{i+1})$.
The same argument with the roles reversed, keeping $u_i$ and
trying the next fall, gives $g_{E_i}(d_{i+1})\le g_{E_i}(d_i)$
up to the step taking $d$. A weak inequality between two gap
numbers persists on passing to a subset of the positions used
to compute them. Indeed any separator in the subset was already
a separator in the larger set. Passing to $E_s$ and chaining
the inequalities gives
\begin{equation}\label{eq:gap}
       g_{E_s}(u_s)\le g_{E_s}(u),\qquad
       g_{E_s}(d)\le g_{E_s}(d_s).
\end{equation}
For a neutral candidate, try the entire next step of that type.
The tied score at $s$ again ensures equality of scores in each
adjacent comparison up to its use. The first inequality in
\eqref{eq:gap} suffices.

\emph{Orientation.}
Only one possible improvement remains. Suppose there is equality
in both parts of \eqref{eq:gap}, $d_s<u_s$, and $u<d$.
We have $g_{E_s}(d_s)\le g_{E_s}(u_s)$ and
$g_{E_s}(u)\le g_{E_s}(d)$. The two ties force all four
gaps equal. We claim $u>d_s$. If $u=u_s$ this holds. Otherwise
$u_{s+1}>d_s$, since replacing $u_s$ by a rise before $d_s$
would improve the rise gap or, at a tied gap, the orientation.
There was no separator at level $s$. To propagate the strict
inequality we now keep the new separator at level $s+1$.
Project the remaining adjacent rise inequalities onto
$E_{s+1}$, which contains $d_s$. The separator $d_s$ forces
$u>d_s$. Reversing the argument and keeping $u_s$ as a separator for
falls gives $d<u_s$. Thus
\[
 \underbrace{d_s}_{\in E_{s+1}}\ <\
 \underbrace{u\quad<\quad d}_{\notin E_{s+1}}\ <\
 \underbrace{u_s}_{\in E_{s+1}} .
\]
The gap equality for the rises leaves no position of $E_s$
between $u$ and $u_s$. The next position of $E_{s+1}$ after $u$
is therefore $u_s$, of the same letter. This contradicts
Lemma~\ref{lem:alignment} at $s+1$. Passing only to $E_s$ in
this last argument would have lost the separator.
\end{proof}

\begin{proposition}\label{prop:normal}
Every prescribed face has a unique normal completion in the full
fibre. It is the first completion in \eqref{eq:order}.
\end{proposition}
\begin{proof}
Suppose two normal completions first differ in the word at $s+1$.
Let $t$ be the next fixed rank after $s$. Identify positions by
the order-preserving correspondence between the two occurrences
of the same word $X_t$. Both occurrences of $X_s$ are leftmost
in this word by Lemma~\ref{lem:alignment}. The correspondence
therefore identifies the sets at $s$ and then, by successive
greedy matching, at every lower rank. Hence it transports the
history used to rate any candidate at $s$. Each actual first
step is a candidate across the other stretch. Lemma~\ref{lem:best}
gives a tie. The two steps yield the same word, a contradiction.
Existence was proved at the start of the section.
\end{proof}

Prescribe the common face of any two facets. The later facet is
not the first completion, hence has an improving trial at a rank
outside the common face. Lemma~\ref{lem:project} gives the required
earlier facet. This proves shellability in the full fibre.

\begin{corollary}[Test for old ridges]\label{cor:test}
The ridge obtained by deleting $X_{i+1}$ is old if and only if
one of
\[
       (u_i,d_{i+1}),\qquad (u_{i+1},d_i),\qquad
       (u_{i+1},d_{i+1})
\]
is a candidate of strictly better rating at $i$. In particular
only the last need be considered for distinct types or for two
neutral steps.
\end{corollary}
\begin{proof}
Prescribe the ridge. Its sole free rank is $i+1$, so the result
follows from Proposition~\ref{prop:normal} by listing the
possibilities other than the original step.
\end{proof}

\subsection{Passing to a language}\label{sec:inherit}

\begin{lemma}[Extreme improvement]\label{lem:extreme}
If a trial improves, some extreme trial improves. In fact every
word with a best trial rating is obtainable by an extreme trial.
\end{lemma}
\begin{proof}
For a pair, keep an endpoint attaining $M$ in \eqref{eq:retain}.
If it is the fall, take the first unused rise of the type in
$E_{i+2}\setminus E_i$. If it is the rise, take the last unused
fall. The maximum label can only increase, hence so can the
retained score. At a tie the updated record and type priority
are unchanged. Moving a rise left or a fall right cannot worsen
the remaining entries. Equal ratings produce equal words.
A neutral trial is already extreme.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:common}]
By (R) every facet in $\Lang$ is a full fibre facet. Suppose
one has an improving trial at rank $i+1$. Let $I$ be the
\emph{direct} leftmost occurrence of $X_i$ in $E_{i+2}$. Thus
$I\le E_i$ componentwise. If $I=E_i$, Lemma~\ref{lem:extreme}
and $(\mathrm E_0)$ give an improving trial within $\Lang$.

Otherwise take any extreme addition at $I$ inside $E_{i+2}$,
which exists since the rank gap is two. Its word lies in $\Lang$.
Substitute this word at $i+1$. The new occurrence of $X_i$ is
exactly $I$. Indeed it is weakly to the left of $I$ by projecting
the addition to the leftmost lift and rematching $X_i$, and $I$
was already leftmost in $E_{i+2}$. Hence the lowest changed
position set wins, as in Lemma~\ref{lem:project}. We have found
an earlier chain inside $\Lang$ in both cases. In the second case
there was no need to improve a rating at the old occurrence.

Consequently a surviving facet has exactly its former old ridges.
Take any face of the induced complex. Its first completion in
$\Lang$ must be normal in the full fibre, since an improving
trial at a free rank would give an earlier legal completion by
changing that rank alone.
This proves the assertion on first completions. The same exchange
outside the common face of two facets gives a shelling in $\Lang$.

For a facet $D$ of the full fibre and $G\subseteq D$,
Proposition~\ref{prop:normal} and Corollary~\ref{cor:test} give
\begin{equation}\label{eq:partition}
  D\text{ is the first completion of }G
              \quad\Longleftrightarrow\quad \res(D)\subseteq G .
\end{equation}
Apply this with $G=\res(D)$. If $G$ survives, so does $D$.
The reverse implication is immediate. This verifies the hypothesis
of \cite[Theorem~10.1]{BWII} directly. For a nonempty collection
of languages, $(\mathrm E_0)$ passes to the intersection. For each comparable
pair in the intersection, the first completion of the empty face
survives in every language. It gives (R) for that pair, including
the case of a single step.

It remains to check $\cD$. We use the extreme insertion argument
of He \cite[\S3]{HeD}, \cite[Appendix~A.1]{HeS} in each coordinate.
In terms of minimal completion, prescribe one of the two new
letters and complete it with its extreme mate.
Fix any embedding of a lower word in
an upper word, both in $\cD$. Every extreme addition is legal.
Indeed, at a cut between letters the height of the lower word
can decrease only if the cut sees the new fall but not the new
rise. If the rise was first among the omitted rises of its type,
the cut sees no omitted rise of that type. If the fall was last,
it sees all the omitted falls of that type but misses at least
one omitted rise. In either case, the upper height is strictly
less than the lower height at this cut. Thus the latter is at
least one. The other heights are unchanged. There is always an
extreme addition if the words differ, proving both conditions.
\end{proof}

\begin{example}[Direct and composite occurrences]\label{ex:five}
Use the five words
\[
 \fl{UDH},\quad
 \fl{UUDHD},\quad\fl{UDHH},\quad\fl{UHDH},\quad
 \fl{UUDHDH}.
\]
Only the first and last are two ranks apart. The direct occurrence
is $\{1,3,4\}$, with additions giving the first two middle words.
This verifies $(\mathrm E_0)$, and (R) holds. The lift through
$\fl{UHDH}$ has bottom $\{1,5,6\}$. Adding positions $2,3$ there
is extreme and gives the missing $\fl{UUDDH}$. Requiring the test
at all two-step composites would be strictly stronger. It implies
the direct test in the presence of (R). Indeed the first completion
in the language would then have no improving trial by
Lemma~\ref{lem:extreme}, hence it would use the direct occurrence
by Lemma~\ref{lem:alignment}.
\end{example}

An improving trial itself may leave the language. In the chain
$\fl{UD},\fl{UUDD},\fl{UDUDUD}$ the first two sets are
$\{1,4\}$ and $\{1,3,4,6\}$. The trial $(5,2)$ has a nonempty
score, but reads $\fl{UDDU}$. Keeping position $2$ and moving
the rise to $3$ improves it further and reads $\fl{UDUD}$.
The constant bound in Corollary~\ref{cor:test} concerns comparisons
after the history is given. It does not include the cost of lifting
the chain.

\begin{proof}[Proof of Corollary~\ref{cor:sign}]
A facet has one vertex of every internal rank. By
\eqref{eq:partition}, $f_S$ counts the facets whose restriction
ranks lie in $S$. Boolean inversion gives the assertion for $h_S$,
the restriction-face formula for balanced shellable complexes
\cite[Proposition~3.6]{StanBalanced}.
Grouping chains by their last internal word gives
$\mu(A,B)=-\sum_G(-1)^{|G|}$, with the empty face included.
This proves the sign formula. The homotopy assertion follows from
the shelling theorem \cite[Theorem~4.1]{BWI}, or from the
rank-selected version below.
\end{proof}

\subsection{Compatible sphere summands}\label{sec:bouquet}

We record how the classical rank-selection and homology-facet
arguments \cite[\S4]{BWI}, \cite[Theorem~10.1]{BWII} behave under
these inclusions. Write $D|_S$ for the vertices of $D$ at ranks
in $S$, and $D^*$ for the rank set of $\res(D)$.

\begin{corollary}\label{cor:compatible}
Fix the endpoints and a nonempty $S\subseteq[r-1]$. The complex
of chains at ranks in $S$ is homotopy equivalent to
\begin{equation}\label{eq:wedge}
             \bigvee_{\substack{D\text{ surviving}\\D^*=S}}
                   \mathbb S^{|S|-1}.
\end{equation}
The equivalences can be chosen simultaneously for all admissible
languages, so that inclusion is inclusion of the indicated summands.
In particular the reduced integral homology groups have compatible
bases.
\end{corollary}
\begin{proof}
In the full order keep $D|_S$ at its first appearance. By
\eqref{eq:partition} this happens exactly when $D^*\subseteq S$.
The new faces then form the Boolean interval
$[\res(D),D|_S]$. These intervals give a shelling with the same
restrictions, since the old faces in $D|_S$ are precisely the
subfaces omitting at least one vertex of $\res(D)$. The same
description holds in every sublanguage by Theorem~\ref{thm:common}.

Remove the relative interiors of the facets with $D^*=S$,
keeping their boundaries. The remaining subcomplex contracts
to the first facet. Indeed each omitted facet introduced no
proper face. Each later retained facet attaches along a nonempty
proper union of its boundary facets. This union is a cone at
a vertex opposite a missing boundary facet. Its inclusion
is a cofibration between contractible spaces, so the facet
strongly deformation retracts onto it. Peel off the retained
facets in reverse order, stopping at the first.
For $|S|=1$ the remaining subcomplex is just the first vertex.

Collapsing this contractible subcomplex to a point is a homotopy
equivalence \cite[Proposition~0.17]{Hatcher} and gives \eqref{eq:wedge}. Use a standard simplex
with vertices ordered by rank for each summand. By the common
restriction property, the subcomplex being collapsed in a smaller
language is its intersection with the one being collapsed in the
larger language. The quotient maps therefore commute with inclusion.
For $|S|=1$, the first vertex is the basepoint and every other
vertex contributes a copy of $\mathbb S^0$.
\end{proof}

There is a further consequence of Corollary~\ref{cor:test}.
A decision at rank $i$ needs only the prefix through rank $i+1$.
Appendix~\ref{sec:roots} interprets this property in terms of
recursive first atoms and explains the distinction from a
lexicographic shelling.

\section{Which constraints survive exchange?}\label{sec:walls}

The two-step test is sufficient, and its failure does not by itself
decide shellability. For example, retain only $\eps,\fl{UD},\fl{UDDU}$
in the zero fibre. The extreme addition of the last fall and last
rise to $\eps$ gives the missing word $\fl{DU}$. Yet the single
remaining facet was first in the ambient order and keeps its
empty restriction face. We give an exact boundary for the test
in a family of prefix constraints, and then an obstruction
to shellability itself. We close the section with a different
constraint, on the projections to the individual types, that
allows us to prescribe an entire first chain.

\subsection{Nondecreasing boundaries}

Let $b_i\colon\NN\to\NN$ be nondecreasing. In each fibre retain
the words satisfying, for every prefix and type $i$,
\begin{equation}\label{eq:wall}
                 y\le b_i(x),
\end{equation}
where $x$ and $y$ count its rises and falls of type $i$.
Allow at least one neutral letter.

\begin{proposition}\label{prop:walls}
Condition $(\mathrm E_0)$ holds in every fibre if and only if each $b=b_i$
satisfies
\begin{align}
 b(x+1)&\le b(x)+1, \label{eq:slope}\\
 b(x+1)=b(x)&\quad\Longrightarrow\quad b(v)\le b(x)+1
                                  \quad\text{for every }v. \label{eq:plateau}
\end{align}
Condition \eqref{eq:slope} alone gives (R). Under both conditions,
below any retained upper word in its fibre, replacing $b_i(x)$
by $b_i(0)+x$ leaves the set of words unchanged.
\end{proposition}

A jump of two already defeats an extreme addition at the
end of a word. The role of a neutral letter is to fix the
places of rises witnessing a plateau followed by two gains.
See Appendix~\ref{app:wall} for the proof.

Thus the good boundaries in this proposition do not yield new
interval types beyond constant height bounds. The common-order
assertion also applies when a bound changes at a prescribed
marker. For example, fix the multiplicity of a neutral letter
$H$ and let each height have a lower bound depending on the
number of $H$'s so far. All occurrences retain every $H$,
so at any cut the bounds agree for the lower and upper words.
The extreme-addition proof applies. At $[H,\fl{UDHDU}]$ a floor
of zero before $H$ and $-1$ after it keeps
$\fl{UDH},\fl{UHD},\fl{HDU}$ and excludes $\fl{DHU}$.
Here height is cumulative across the marker.

\subsection{Two colours with a common stack}
Let the rises $U,V$ push their respective colours and the falls
$D,W$ pop the corresponding colour, which must be on top.
Start and end with the stack empty. We still compare by literal
subsequence, allowing the matching to change.

\begin{proposition}\label{prop:stack}
In this order the interval with endpoints
\[
             A=\fl{UVUDWD},\qquad B=\fl{UVWDVUDVWUDW}
\]
has a pure, disconnected one-dimensional open interval complex.
There is no shelling and $\mu(A,B)=1$ although the rank
difference in this interval is three.
\end{proposition}
\begin{proof}
The table gives the full open interval.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Four pairs & All larger words with five pairs\\
\midrule
$\fl{UDVUDWUD}$ & $\fl{UDVUDVWUDW},\ \fl{UVWDVUDWUD}$\\
$\fl{UVWVUDWD}$ & $\fl{UVWDVUDWUD}$\\
$\fl{UVWUDVWD}$ & $\fl{UVWDUDVWUD}$\\
\bottomrule
\end{tabular}
\end{center}
For a direct enumeration, form the words with $k=4,5$ pairs
recursively as $UpDq$ and $VpWq$, with $p,q$ any stack words
using $k-1$ pairs in total, starting from the empty word.
Keep those containing $A$ and contained in $B$. Comparing the
two lists gives the table. Equivalently, scan all $2^{12}$
subsets of the upper positions, discard invalid readings and
identify equal words. The first two rows give a four-vertex
path and the last row a separate edge. All maximal faces are
edges. The first edge from the second component to be entered
cannot meet an earlier edge at a vertex. Finally the alternating
chain count gives $-1+6-4=1$.
\end{proof}

\subsection{When each projection changes once}\label{sec:twolevels}

There is a case in which the order on words admits more than a
shelling. One can prescribe the entire first branch of a recursive
atom ordering. Here we allow an arbitrary partition of an alphabet
into types. Write $\pi_i$ for projection to the letters of type $i$.
Neither the words nor their projections need be balanced.

\begin{theorem}[Endpoint projections]\label{thm:twolevels}
For $A\sub B$ take the induced order on
\[
 \mathcal T(A,B)=
 \{X:A\sub X\sub B,\quad
       \pi_i X\in\{\pi_i A,\pi_i B\}\text{ for every }i\}.
\]
It is graded by the number of projections differing from those of
$A$. In each subinterval and for any one prescribed maximal chain,
there is a recursive atom ordering with that chain first. In
particular the interval is CL-shellable.
\end{theorem}

This applies to the \emph{whole} interval in $\cD$ if the number
of rises of each type and the multiplicity of each neutral letter
increase by at most one. Indeed each projected length in the
interval must be one of its two endpoint lengths, forcing the
corresponding word. Conversely each endpoint projection is legal.
The two ranks differ only by $\rk(A)$. For one height and one
neutral letter the rank difference here is at most two. With
many types it is unbounded, even for the one-period intervals
of Section~\ref{sec:distinct}.

The request concerns one chain at a time. It imposes no single
choice on all intervals. Appendix~\ref{app:prescribed} proves the
theorem by two scans, independently of the common shelling.

\section{What one occurrence contributes}\label{sec:cap}

Fix a rank difference $r\ge1$. We first keep the mark of each face,
then compare its contribution with flag numbers for sets of positions.
The final comparison will be with pairs of permutations.

\subsection{Remembering the bottom occurrence}

Order the occurrences of $A$ in $B$ componentwise, from left to
right. Recall $e(F)$ from Section~\ref{sec:summarycap}. Refining
a face can only move its mark to the right. Indeed at the step
that is split, any composite of two embeddings is weakly to the
right of the direct leftmost embedding. The earlier words occupy
the same relative indices in the lower word of that step.

\begin{proposition}\label{prop:mark}
For an admissible language, $h_S(E)$ counts precisely the facets
$D$ for which $D^*=S$ and $e(D)=E$. For every nonempty order ideal
of occurrences, the faces marked in that ideal form a pure shellable
subcomplex, with the same restriction faces and first completions
as in the ambient shelling.
\end{proposition}
\begin{proof}
If $D$ first completes $F$, successive ranks prescribed by $F$
give stretches of a normal completion. By Lemma~\ref{lem:alignment}
the lift of $D$ at their boundaries is precisely the lift of $F$.
In particular $e(D)=e(F)$. The partition \eqref{eq:partition}
therefore splits according to $E$ before Boolean inversion, proving
the counting formula. The ideal gives a subcomplex by monotonicity
of the mark. For each of its faces it retains the first completion.
Consequently the maximal faces still have all ranks. An old ridge
is still old, since its first completion is retained. This gives
the inherited shelling and restrictions.
\end{proof}

For binary Dyck words the count already follows by grouping the
shelling partition of \cite[Lemma~3.1 and Proposition~3.4]{LiD}
by bottom occurrence. Alignment there keeps the bottom mark
unchanged on first completion.

In particular $h_S(E)\ge0$, and enlarging the language preserves
each counted facet by Theorem~\ref{thm:common}. The proof of
Corollary~\ref{cor:compatible} applies also to the ideal subcomplexes.
This gives a topological meaning to an individual contribution.
For $S\ne\varnothing$ write $K_I$ for the complex selected at $S$
in the subcomplex for an ideal $I$. Take $I$ to consist of all
marks weakly to the left of $E$ and put $I'=I\setminus\{E\}$.
If $I'$ is nonempty, the relative integral homology of
$(K_I,K_{I'})$ is free of rank $h_S(E)$ in degree $|S|-1$ and
zero elsewhere, by the compatible bases and the exact sequence
of the pair. If $E$ is the least mark, use reduced homology of
$K_I$ instead.

Return to $[\fl H,\fl{HUDH}]$, this time appending one $\fl H$
to the top only. Select both internal ranks. Over the fourth
position the legal position interval is Boolean on the three
units $1,23,5$, so its open complex is a hexagon. The edges
with mark $4$ in the word complex are
\[
 \fl{HH}<\fl{UDHH},\qquad
 \fl{UDH}<\fl{UDHH},\qquad
 \fl{UDH}<\fl{HUDH}.
\]
The outer vertices $\fl{HH},\fl{HUDH}$ have earlier mark.
Collapsing the earlier ideal closes this path into a circle.
Over position $5$ the source is again a hexagon, but all faces
read with earlier mark. The two maps thus retain one circle
and lose one, respectively.

The mark is defined before any choice of type priorities. There is
precedent for grouping contributions by embedding in ordinary and
generalized subword order, notably \cite[\S3.3, (3.1)]{McNS}.
Here the group is specified on \emph{every face}, even when
two adjacent ranks are far apart. Appendix~\ref{app:splice}
uses this distinction to compare flag numbers under concatenation.

\subsection{Two matrices on positions}\label{sec:matrices}

Fix $T=[|B|]$. Write $\cP$ for the poset of balanced subsets of $T$,
and $\cP_{\Lang}$ for its subposet reading words in $\Lang$. For
either poset write $p_S(E)$ for the flag $h$-number of its interval
$[E,T]$, using a superscript to specify the poset. All occurrences
are distinguished in these posets. We use the ambient ranks $\rk$
and the alternating sum \eqref{eq:flags}, even if some ranks of
the restricted position interval are absent.

\begin{proposition}\label{prop:compare}
For every admissible $\Lang$,
\[
                h_S(E)\le p_S^{\cP}(E).
\]
If $\Lang$ satisfies $(\mathrm E_*)$, allowing all extreme
additions at every occurrence for every comparable pair, then
\begin{equation}\label{eq:legal}
       h_S(E)\le p_S^{\cP_{\Lang}}(E)\le p_S^{\cP}(E).
\end{equation}
The extra hypothesis holds for $\cD$.
\end{proposition}

The qualification in \eqref{eq:legal} is essential. In
Example~\ref{ex:five}, take $E=\{1,5,6\}$ and $S=\{1\}$.
One middle word gives this mark and the empty face does not,
so $h_S(E)=1$. Only one of the two intermediate position sets
above $E$ is retained, giving $p_S^{\cP_{\Lang}}(E)=1-1=0$.
All inequalities can be strict in $\cD$. For $[\eps,\fl{UDUDH}]$
and $S=\{1\}$, the three terms in \eqref{eq:legal} are $1,3,4$,
while $C_3(S)=8$. Indeed there are two distinct words, four legal
sets of positions and five balanced sets at the first rank.

Work for now in $\cP_{\Lang}$. Retain the absolute ranks
$D=\rk(A)+(\{0,r\}\cup S)$, where addition translates a set.
On the retained sets define unitriangular matrices
\[
 Z(X,Y)=\ind_{X\subseteq Y},\qquad
 G(X,Y)=\ind_{\text{$X$ is the leftmost occurrence of $B[X]$ in $Y$}} .
\]
Write $\nu=Z^{-1}$ and
$\epsilon(X,Y)=(-1)^{|D\cap(\rk(X),\rk(Y)]|}$ for $X\subseteq Y$,
with $\rk(X)=\rk(B[X])$. This sign is multiplicative along chains.
Put $w(X,Y)=\epsilon(X,Y)G^{-1}(X,Y)$. Then
\begin{equation}\label{eq:weights}
           w(E,T)=h_S(E),\qquad
           \epsilon(E,T)\nu(E,T)=p_S^{\cP_{\Lang}}(E).
\end{equation}
In fact a sequence of strict $G$-steps is exactly the lift of the
chain of readings with prescribed bottom occurrence. A chain with
$k$ internal vertices contributes $(-1)^{k+1}$ to the inverse.
The second identity follows by counting all position chains. This
is the usual weighted incidence inversion \cite[\S2 and Lemma~3.4]{EGR}. It
applies without admissibility. With admissibility all $w(X,Y)$
are nonnegative by Proposition~\ref{prop:mark} applied to the
subinterval in the word $B[Y]$, with the ranks strictly between
$X,Y$ translated to relative ranks. The diagonal value is one.

\subsection{A positive comparison formula}\label{sec:pivot}

For $X\in\cP_{\Lang}$ with $X\subsetneq T$ and $K\subseteq T\setminus X$, call $Y$ a
hit if $(Y\setminus X)\cap K\ne\varnothing$. Define
\begin{equation}\label{eq:hit}
 Q_K(X,T)=-\epsilon(X,T)
       \sum_{\substack{X\subsetneq Y\subseteq T,\ \rk(Y)\in D\\
                       Y\in\cP_{\Lang},\ Y\text{ a hit}}}\nu(Y,T).
\end{equation}
Write $\overline Q_K$ for the same sum over misses. We allow
$\rk(X)\notin D$ here. Let $K_X$ be the positions active at $X$.
By Lemma~\ref{lem:greedy}, hits for $K_X$ are precisely the strict
supersets in which $X$ fails to be leftmost. Thus multiplying
$\nu=G^{-1}-G^{-1}(Z-G)\nu$ entrywise by the signs gives
\begin{equation}\label{eq:loss}
 p_S^{\cP_{\Lang}}(E)
 =h_S(E)+\sum_{\substack{E\subseteq X\subsetneq T\\
                    X\in\cP_{\Lang},\ \rk(X)\in D}}
                      w(E,X) Q_{K_X}(X,T).
\end{equation}
One cannot infer the signs of these corrections simply by comparing
the entries of $G$ and $Z$.

\begin{lemma}[Prescribed positions first]\label{lem:hit}
Let $X\in\cP_{\Lang}$, $X\subsetneq T$. Assume $(\mathrm E_*)$ for all rank
differences. In
$[X,T]$ there is a recursive atom ordering putting the atoms
hitting $K$ first. Its shelling and all first completions restrict
under passage to a smaller language satisfying the same hypothesis
and retaining $B[X],B$. In particular $Q_K,\overline Q_K$ are
nonnegative and increase weakly under enlargement.
\end{lemma}

\begin{proof}
Fix any priority on $T\setminus X$ putting $K$ first.
Order the atoms by the first position $p$ in priority among
their new positions. For a common $p$, prefer a farther right
mate if $p$ is a rise and a farther left mate if $p$ is a fall.
A neutral position requires no mate. In any $Y\supsetneq X$,
the first atom below $Y$ is obtained by taking the first position
of $Y\setminus X$ and its best available mate, when needed.
Indeed the relevant counts in $Y\setminus X$ are equal and
$(\mathrm E_*)$ applies to the copy on $X$ in $B[Y]$,
even if the rank gap is large. This also proves gradedness.

Let $L$ be an atom, with first new position $p$. Mark in
$T\setminus L$ every position of higher priority than $p$ and
every better mate of $p$. Call the marked set $K'$. For $Y\supseteq L$,
\[
 Y\text{ contains an atom earlier than }L
 \quad\Longleftrightarrow\quad (Y\setminus L)\cap K'\ne\varnothing .
\]
The forward direction uses the ordering, the reverse the first
atom rule inside $Y$. Continue recursively above $L$ with $K'$
first, breaking remaining ties by a fixed order. This gives
condition (i) of \cite[Definition~5.10]{BWI}. For (ii), if $Y$
also contains an earlier atom, the first step from $L$ inside
$Y$ hits $K'$ and hence lies above an earlier atom.

To see the shelling directly, order saturated chains by this
successive choice of atoms. For two chains starting differently,
let $L$ start the later chain and let $Y$ be their next common
element, possibly $T$. If the next step above $L$ hits $K'$,
replace $L$ alone. Otherwise take a chain from $L$ to $Y$ starting
with a hit and continue along the later chain. This suffix is
earlier and preserves all common vertices above $L$. Apply induction
to the two suffixes. With equal first atoms apply induction at once.
The case of length one is immediate.

A first completion takes the first available atom under the next
prescribed set at every step. Thus it survives, and all old
ridges of surviving facets persist. If $K\ne\varnothing$, the
chains starting with a hit shell the complex of hits in $(X,T)$.
Every face there extends to one of them by the first atom rule.
These statements persist on retaining the ranks in $D$, by the
first-appearance argument of Corollary~\ref{cor:compatible}.
Write $u=|D\cap(\rk(X),\rk(T))|$. Expanding \eqref{eq:hit}
by the first strict superset, possibly $T$, gives $(-1)^{u+1}$
times the reduced Euler characteristic of this complex. Thus it
counts the homology facets in the initial segment, those introducing
only themselves. The complementary sum counts the remaining
homology facets, since the two sums give the flag number for
$[X,T]$. For $u=0$ count the empty face once, assigned by whether
$T$ hits. For $K=\varnothing$ assign everything to misses.
The counts persist under enlargement since restrictions and first
atoms of surviving chains are unchanged.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:compare}]
Equation~\eqref{eq:loss} now gives the first inequality in
\eqref{eq:legal}. Taking the sum of the two counts in
Lemma~\ref{lem:hit} gives the second. For a general admissible
language compare its marked contribution with that in the full
fibre by Proposition~\ref{prop:mark}, then use \eqref{eq:legal} there.
\end{proof}

The condition $X\in\cP_{\Lang}$ in Lemma~\ref{lem:hit} matters.
In $\cD$ take $B=\fl{UDUDUD}$, retain all ranks, and try
$X=\{2,3\}$, $K=\{5\}$. The reading $\fl{DU}$ is balanced but
illegal. Only $T$ is a legal hit, so the right side of
\eqref{eq:hit} would be $-1$.

In the full fibre every position interval is totally semimodular.
Take the union of two distinct covers of one element, adding
a mate from a given common upper bound if the covers share a new
position. This gives a common cover inside that bound. Hence
\cite[Lemma~7.1 and Theorem~5.11]{BWI} already apply to the filter
of hits with a bottom adjoined, followed by rank selection
\cite[Theorem~10.5]{BWII}. Even a Dyck position interval can lose
this property. Above $\{1,8\}$ in $\fl{UUDDUUDD}$ add $\{3,5\}$
or $\{4,6\}$. Their only possible common cover reads
$\fl{UDDUUD}$, which leaves the language. For prescribed atom
orders more generally see \cite[\S2]{Tancer}. Lemma~\ref{lem:hit}
concerns position sets. It gives no CL-labelling of the word order.

\subsection{Lifting integral cycles one occurrence at a time}\label{sec:lift}

Equation~\eqref{eq:loss} has a chain-level explanation. Use augmented
simplicial chains over $\ZZ$, in increasing rank order. The complex
with just the empty face contributes $\ZZ$ in degree $-1$. A void
family contributes zero. Put $d=|S|-1$. Write $P$ for the chains of
the open position interval $(E,T)$ in $\cP_{\Lang}$ selected at $D$.
Write $W$ for the selected word chains with marks $\le E$, modulo
those with marks $<E$ in componentwise order. In both complexes
faces may use any subset of the selected interior ranks.

Read a position chain, retaining its word face if marked $E$ and
sending it to zero otherwise. This gives a chain map $p$ from $P$
to $W$. Indeed the mark can only lie weakly to the left of $E$.
When greedy matching moves a parent set to the left, transport the
child by the increasing correspondence between the two copies of
the parent word. Greedy matching can move this child only farther
left or leave it fixed. Deleting a vertex can only decrease the
mark. Every basis face of $W$ lifts by greedy matching. The issue is
to lift \emph{cycles}. In the opening example with $E=\{4\}$ the
single vertex $\fl{UDH}$ is a relative cycle. It lifts to the
difference of the position vertices $\{2,3,4\}$ and $\{1,4\}$.

For each index $X$ of the sum in \eqref{eq:loss}, let $U_X$ be the
augmented chains on the selected hits for $K_X$ in $(X,T)$, taken
to be zero if $T$ misses. For $X\ne E$ let $L_X$ be the analogue
of $W$ in the top word $B[X]$ with bottom occurrence $E$ reindexed
inside $X$. Let $l,u$ count selected ranks strictly between $E,X$
and $X,T$, respectively.

\begin{theorem}[Integral comparison]\label{thm:lift}
Assume $(\mathrm E_*)$ for every occurrence of every comparable
pair, of arbitrary rank difference. Use only position sets
reading words in $\Lang$. Then $H_d(p)$ is onto.
Its kernel has a filtration with successive quotients
\begin{equation}\label{eq:pieces}
  H_d(U_E)\quad (X=E),\qquad
  H_{l-1}(L_X)\otimes H_{u-1}(U_X)\quad (X\ne E).
\end{equation}
These groups are free of the ranks in the sum in \eqref{eq:loss}.
The maps and filtration respect inclusions of such languages.
\end{theorem}
\begin{proof}
Order the indices $X$ by rank, then lexicographically by increasing
position tuple. At equal rank there is no preliminary comparison
of cardinalities in this filtration. Include $E,T$ in a position chain for the following
operation only. For an initial segment $J$ of indices, normalize
the chain at the entries in $J$, which form a bottom segment.
Starting in their first unprocessed parent, re-embed their readings
successively from the top down by leftmost matching. If $E$ moves,
return zero. Denote the resulting linear operator by $N_J$.
A moved set stays weakly to the left. For a nonzero output the new
processed sets contain $E$, keep their readings and remain in $J$ by the
rank and tuple order. They are leftmost in their immediate parents.
Unprocessed entries stay put. Thus $N_J$ is idempotent.

\front{Quotient chains}
For a vertex deletion $\partial_i$ and initial segments $I\subseteq J$,
\[
       N_J\partial_i=N_J\partial_i N_J,\qquad N_J N_I=N_I N_J=N_J .
\]
In a nonzero intermediate result a processed set that has moved
to the left is still in the same initial segment. The unprocessed
upper part stays unchanged except for the possible deletion of
one of its entries. It and the readings therefore give the same
final normalization on both sides, even when the first unprocessed
parent is deleted. To check zero, deleting a processed vertex
replaces two successive leftmost matches by a direct one, weakly
earlier in every coordinate. Skipping the first unprocessed
parent enlarges the available set and has the same effect.
Deleting a higher vertex makes no change. When processing additional
parents, the old parent itself moves weakly left with the same
reading. In every case the bottom match stays strictly earlier
than $E$. The identity $N_I N_J=N_J$ simply says that every
$J$-normalized chain is already normalized at $I$.

Consequently the kernels form an increasing sequence of chain
subcomplexes. The quotient $P_J=P/\ker N_J$ has the normalized
chains as basis, with boundary given by deletion followed by
normalization. Indeed $N_J$ need not commute with deletion. In
$[\eps,aba]$ on neutral letters the fully normalized chain
$\{3\}\subset\{2,3\}$ leaves $\{3\}$ on deleting its upper vertex,
which normalizes to $\{1\}$. At the last stage these chains are the unique greedy
lifts of the basis of $W$ and the composite quotient map is $p$.

\front{One step}
Suppose $J$ adds $X$ to $I$. A normalized basis chain $C$ of $P_I$
changes precisely when it contains $X$ and its next set hits $K_X$,
allowing $X=E$ and the next set to be $T$. Call these chains
defective at $X$. The kernel of this step has basis
\[
                         C-N_J C
\]
over the defective chains. Each difference has exactly one defective
coordinate, with coefficient one. Its boundary in this basis can
therefore be read off at the defective coordinates. The term $N_J C$
cannot contribute there. It is zero or replaces $X$ by a strictly
earlier copy, and deletion followed by $N_I$ cannot restore $X$.

For $X=E$ the defective coordinates give $U_E$. Otherwise a defective
chain consists of a greedy lift of a basis face of $L_X$, then $X$,
then a basis face of $U_X$. Hitting persists upwards. Deleting $X$
removes the defect, a deletion below it gives the relative boundary
of $L_X$, and a deletion above it keeps the lower chain unchanged.
With $a$ lower vertices the latter has the extra sign
$(-1)^{a+1}=(-1)^{a-1}$. Thus the step kernel is $L_X\otimes U_X$
shifted up two degrees, including when one of the faces is empty.

In particular, writing $D_X=U_E$ at $E$ and
$D_X=(L_X\otimes U_X)[2]$ otherwise, we have proved the
short exact sequence of complexes
\[
   0\longrightarrow D_X\longrightarrow P_I
     \xrightarrow{\,N_J\,} P_J\longrightarrow 0.
\]
The first map uses the displayed differences. On the two quotients
the arrow labelled $N_J$ uses their normalized boundaries.

\front{Homology}
By Lemma~\ref{lem:hit} and Proposition~\ref{prop:mark}, the factors
have free homology concentrated in their indicated degrees. This
includes empty rank selections by the augmentation conventions.
For $X\ne E$ we have $l+u+1=|S|$. The integral tensor product formula
therefore gives homology of the step kernel only in degree $d$,
as in \eqref{eq:pieces}. The long exact sequence gives surjectivity
in degree $d$ at every step and injectivity from the top homology
of the step kernel, since there are no chains in degree $d+1$.
Taking kernels of the successive composite maps on $H_d(P)$ gives
the asserted filtration. The ranks follow from \eqref{eq:weights}
and the Euler calculation for hits. Use the same list of indices
for all languages, taking identity steps at absent sets.
Normalization preserves all readings whenever nonzero, so these
quotients and their kernel identifications commute with inclusion.
\end{proof}

\front{Two nonzero quotients}
Take the top $\fl{UUDHDH}$ of Example~\ref{ex:five}, now in
$\cD$ with empty bottom and $S=\{1,2,3\}$. Counting vertices,
edges and triangles gives $(22,66,48)$ on positions and
$(10,24,16)$ on words. Thus the map on $H_2$ has
source of rank three and target of rank one. To see the two
losses, write position sets without braces. For $X=236$ the
active set is $14$. The lower complex has the two vertices
$\fl{UD},\fl H$ and the upper hit complex has the two vertices
$12356,2346$. This gives the tensor product of two reduced $H_0$ groups.
At this step $23<236<12356$ normalizes to $13<136<12356$.
The reading of the middle set is still $\fl{UDH}$. In its new
copy the lower $\fl{UD}$ now uses position $1$.
For $X=2456$ the active set is $1$. Below $\fl{UHDH}$ the
vertices $\fl{UD},\fl H$ both lie below $\fl{UHD},\fl{UDH}$,
and $\fl{HH}$ adds a leaf at $\fl H$. The resulting $H_1$ pairs
with $H_{-1}$ above $X$ since $T$ hits. Both quotients have rank
one, exhausting the kernel.

\begin{remark}[Simultaneous splittings]\label{rem:splits}
With the endpoints, $S$ and $E$ fixed, sections on top homology
can be chosen compatibly for all these inclusions, without any
claim of uniqueness. Indeed $H_d(W)$ has a compatible basis
indexed by the selected homology facets marked $E$, by
Corollary~\ref{cor:compatible} and passage to the two mark ideals.
For a given index, intersect all languages in which it occurs.
Extreme addition is preserved by intersection. All its required
vertices survive there, and its restriction face is unchanged.
Thus the index has a least supporting language. Choose a preimage
of the basis element under $H_d(p)$ there and use its image in
every larger language. The same argument applies to each step
of the kernel filtration, using tensor products of these bases
with the hit bases of Lemma~\ref{lem:hit}. For the latter use
the same collapse as in Corollary~\ref{cor:compatible} on the
initial segment. A missing index contributes zero.
For clarity, start at the last quotient and work backwards.
At each step lift every already chosen generator in its least
supporting language, then adjoin the kernel basis for that step.
The short exact sequence on top homology proves these form a
basis at every language. Each generator retains its least support,
since a lift maps back to that generator, and each new tensor
requires precisely its two factors and the reading of the pivot.
This constructs sections of the entire sequence. This is the
elementary lifting property of a direct sum of free diagrams
generated at individual objects \cite[Lemma~4.3]{TV}. Here the
shellings specify the generators.
\end{remark}

\subsection{The homotopy type of the comparison}\label{sec:pinch}

It is possible to follow the losses in \eqref{eq:loss} on the
spaces themselves. In dimension one this requires more than
the calculation on cycles.

\begin{theorem}[Simultaneous wedge projections]\label{thm:pinch}
Assume $(\mathrm E_*)$ as in Theorem~\ref{thm:lift} and
let $d=|S|-1\ge1$.
The map from the selected position complex $P_E$ to
$K_{\le E}/K_{<E}$ given by reading words factors into steps
indexed by the terms of \eqref{eq:loss}, in the order specified
at the start of the proof of Theorem~\ref{thm:lift}.
For the least $E$ take $K_{\le E}$ itself.
In the based homotopy category the entire sequence is isomorphic
to projections of wedges of $d$-spheres. The step for $X$ drops
exactly $w(E,X)Q_{K_X}(X,T)$ spheres. With $A,B,E,S$ fixed
the choices can be made simultaneously so that inclusions of
languages are inclusions of summands.
\end{theorem}

More precisely, take all languages satisfying $(\mathrm E_*)$
and containing the fixed endpoints. Use one list of position
sets for all of them, inserting identities at absent sets.
Choose a common vertex in the intersection language. For
nonleast $E$, first hit an active position above $E$ and refine
to a selected rank. For least $E$, take any vertex of a selected
rank. Follow its image at every step. The assertion concerns
this diagram of based spaces for fixed $A,B,E,S$.

\begin{proof}
\front{Cells}
Realize $P_J$ by one open simplex for each nonempty nonzero
normalized face. Attach its facets by ordered identification
with their normalizations. Collapse a facet normalizing to zero
to a single common point $*$. Include this point only after
processing a nonleast $E$. Before that step, or if $E$ is least,
the empty face gives the usual augmentation. The identities
for $N_J$ show that the attachments agree on intersections.
This constructs a finite CW complex, possibly with loops or
several cells with the same boundary. Its chains, taken relative
to $*$ when present, are $P_J$.
Each surviving codimension-one face maps in rank order onto its
characteristic simplex. Its incidence sign is the deletion sign.
Add these signs for faces with the same image and omit collapsed
faces in the relative chains. For consecutive stages $I,J$,
the map $q$ induced by $N_J$ identifies or collapses cells by
the same rule. Every target cell represents itself at the
previous stage. At the last stage the cells and their attachments
are exactly those of the stated word quotient, by the greedy
lift. The composite on each original simplex is reading followed
by collapse.

\front{The only vertex identification}
At $E$ the map is the identity if $E$ is least. Otherwise it
collapses the complex of hits, which is nonempty and connected
by Lemma~\ref{lem:hit}. Consider an internal step $X$. The only
vertex that can change is $X$. If it does, $E$ is leftmost in $X$
but $X$ is not leftmost in $T$. We claim there is a defective
edge $D$ incident to $X$ at the previous stage.

If a lower internal rank is selected, refine between $E$ and $X$
and take a set at that rank. Replace it by its leftmost copy
in $X$. Composing the bottom match can only move $E$ left,
hence fixes it by minimality in $X$. This gives the edge, with
$T$ following $X$. Otherwise there is a higher selected rank.
Begin above $X$ with an atom hitting $K_X$ and refine up to a
set at that rank. These two sets are still unprocessed and
give the desired edge.

Write $v$ for the other endpoint of $D$, possibly $*$. It is
fixed. We represent $qX$ in the preceding graph by the normalized
vertex, or by $*$ for a zero image. If $q$ kills $D$, the fixed
end must itself be $*$. Thus $qX=v=*$, and we contract the
edge $D$ between the distinct vertices $X$ and $*$.
Otherwise $D'=N_JD$ is another edge at the previous stage,
fixed by $q$. Neither endpoint of $D'$ is $X$, since even after
deletion its earlier copy cannot return to $X$. Its endpoints
are therefore $v$ and $qX$. Fold $D$ onto $D'$ starting from
$v$ \cite[Lemma~2.7.2]{Stallings}. This is a homotopy equivalence of graphs, even if $D'$
is a loop. Indeed add a new edge from $X$ to $qX$ and a triangular
disc bounded by $D$, the new edge and the reverse of $D'$.
It retracts across the new edge. Alternatively contract the new
edge, then retract the resulting bigon onto $D'$.

The loop case occurs already for neutral letters. Take
$B=abaab$, $E=5$, $S=\{1,3\}$, $X=45$.
The edge $45<2345$ becomes $35<2345$ because $35$ reads
$ab$ first in $2345$. The bottom $5$ is preserved through
$35$. But $35$ alone was already erased, since the first $ab$
in $T$ is $12$. The other vertex $2345$ was erased as well.

\front{Surjectivity on fundamental groups}
On the graphs, contract a spanning tree of the hits at the
first nontrivial bottom step. At each internal step make the
above contraction or fold if needed. The remaining map on
graphs is bijective on vertices. Choose the normalized
representative of each target edge. After the contractions
and folds its ends are the unique vertices over the ends
of that edge. Thus these representatives form a copy of the
target graph in the source. In particular the induced map on fundamental
groups is onto. This passes to the spaces since their
one-skeleta surject on fundamental groups.

\front{Dimensions at least two}
The initial complex is simply connected by Lemma~\ref{lem:hit}.
Hence so is each stage. Reduced homology is free and concentrated
in dimension $d$ by the step sequences in Theorem~\ref{thm:lift}.
Apply Hurewicz successively to get $\pi_i=0$ for $1<i<d$
and the natural isomorphism $\pi_d\cong H_d$. Represent the
bases in Remark~\ref{rem:splits} by based spheres, working from
the last stage backwards. Each wedge map is a homology
isomorphism and thus a homotopy equivalence by Whitehead
\cite[Theorem~4.32 and Corollary~4.33]{Hatcher}. The squares
commute up to based homotopy, since agreement on $H_d$
determines the class on each summand.

\front{Graphs}
For $d=1$ start at the word end. Removing the homology edges in
the selected shelling leaves a spanning tree. It restricts to
a spanning tree on the smaller mark ideal when present, so its
image is still a tree after collapse. These trees restrict under
language inclusion as well. Treat the initial collapse of hits
by the corresponding trees of Lemma~\ref{lem:hit}. Indeed,
the first completion of each surviving face is unchanged, so
a surviving hit edge is a homology edge in one hit graph if
and only if it is one in the other. Removing these edges
therefore gives a tree meeting every smaller hit graph in its
own tree. Use the image of the common basepoint throughout.
The remaining hit edges become loops to be dropped.

At an internal step choose the witness $D$, when needed, in the
intersection of the languages containing $B[X]$. Both the need
for it and its image depend only on the positions. A language
missing this word lacks $X$ and both edges of a fold, since
$D,D'$ have the same readings. In a fold keep the name $D'$
and discard $D$. The smaller language retains
its graph as a subgraph after the move, since every merged pair
of distinct vertices includes $X$.
More explicitly, give a merged vertex the name of the fixed end
$qX$. A subgraph missing $X$ retains this name if present and
loses no incident edge. A subgraph containing $X$ makes exactly
the same move as the larger graph. A normalized target edge
already represents itself before the move, hence is never the
discarded defective edge. Thus the preliminary graph
equivalences and the copies of the target graphs are compatible
with inclusion.

Whether a surviving edge is its target representative depends
only on its positions. Choose one orientation for each extra
edge $e$. Let $\bar e$ be its target representative, or the constant path for
an erased edge. Both have the same endpoints. In the target
copy choose a path $c$ from the basepoint to the start of $e$,
in the least language supporting $e$. This language exists by
intersection since the readings of the edge are fixed.
Adjoin the loops $c e\bar e^{-1}c^{-1}$ to any chosen free
basis of the target copy. They give a free basis of the fundamental group of the source graph.
Indeed, using tree paths first, the usual extra generators
are merely multiplied by words in the target generators.
Changing the paths conjugates each extra generator by a target
word. The new loops die under $q$. Work backwards again, using
the same paths in every larger language. Inverses of the
preliminary graph equivalences are natural in the based homotopy
category. A connected graph is a $K(\pi,1)$, so the chosen loops give
based homotopy equivalences from wedges of circles. Agreement
on each free generator makes the projection and inclusion squares
commute up to based homotopy.
This proves the simultaneous projection assertion,
with the counts given by top homology.
\end{proof}

For $d=0$ this can fail. Take neutral $B=aabb$, empty bottom and
$S=\{1\}$. Reading has fibre sizes $2,2$. A projection from
three copies of $\mathbb S^0$ wedged at a point onto one copy
has fibre sizes $3,1$.

\subsection{Taking the union over occurrences}\label{sec:union}

We relate this result to a different comparison, in which one
first puts the sets of positions for \emph{all} bottom occurrences
in a single poset. For $x\in\Lang$ with $x\psub B$ write $\cA^*(x,B)$ for the
proper sets $Y\subsetneq T$ in $\cP_{\Lang}$ with $x\sub B[Y]$.
Use $\cA(x,B)$ when $x\psub B[Y]$ is required. These are the
weak and strict embedding posets of Smith
\cite[Definitions~21 and~23]{Smith}. In the present order
a set determines the embedding, and inclusion already implies
comparison of the readings. A set containing several copies
occurs just once.

\begin{proposition}\label{prop:raounion}
Under $(\mathrm E_*)$, both posets, with bounds
adjoined, are CL-shellable, also after rank selection.
For the weak poset the copies of $x$ can be ordered
lexicographically by position tuple at the first step.
\end{proposition}
\begin{proof}
Take the copies in this order as atoms. Above a copy $X$, a set
$Y$ also contains an earlier copy precisely when $Y$ hits $K_X$.
This is the overlap used by He
\cite[proof of Lemma~3, p.~5]{HeD},
\cite[Appendix~A.3, before (8), p.~13]{HeS}.
Use Lemma~\ref{lem:hit} with these positions first. This gives
the required initial segment above each atom. Moreover, below
each such $Y$ the first cover of $X$ already contains an earlier
copy. These are exactly the two recursive requirements. Now use
\cite[Theorem~5.11]{BWI} and rank selection
\cite[Theorem~10.6]{BWII}, removing the copy rank
for the strict version.
\end{proof}

For ordinary subwords see also \cite[Corollary~60]{Smith}.
The order above a position set here can depend on the root.
It need not be induced by restricting one linear order of
the elements. Indeed the latter requirement in
\cite[Theorem~57(a)]{Smith} fails already for the strict poset
in the ordinary Dyck case, even with a chain as the word interval
(Proposition~\ref{prop:ramsey} below).

A closer precedent is Smith's replacement of embeddings by words,
one rank at a time, in the proof of \cite[Proposition~47]{Smith}.
His intermediate posets $Q_i$ retain embeddings at the upper
ranks and compare them with the words below by reading them
\cite[Lemma~48 and Theorem~50]{Smith}. We also distinguish copies
within a rank. To see the distinction, order the bottom occurrences
by a linear extension of componentwise order. Filter the direct sum
of their position chain complexes by initial segments, and the word
complex by the corresponding mark ideals. Reading preserves these
filtrations, and the maps on successive quotients are exactly the
maps $p$ above. The same description holds on top homology by
the compatible bases. Surjectivity of a total map alone would
not imply this assertion on each quotient.

For the union, the fibre theorem applies directly. Summing
\eqref{eq:loss} over $E$ recovers the formula of
Smith \cite[Theorem~36]{Smith}. Appendix~\ref{sec:ramsey} gives
the details of both comparisons, including the relation to
He's total homology calculation.

\subsection{When no contribution is lost}\label{sec:equality}

\begin{proof}[Proof of Theorem~\ref{thm:cap}]
The full position interval $[E,T]$ is a direct product.
Each paired type supplying $k$ new pairs contributes two Boolean
lattices on $k$ positions taken in equal ranks. Each unused neutral
\emph{position} contributes a two-element chain. Give the two rows
of positions labels $1,\ldots,r$, in the same order of factors,
using for a neutral position the same label in both rows. A factor
occupies a consecutive block in each row.

\front{Types}
A saturated position chain gives two permutations in which each
column takes its two labels from the same block. Conversely such a
pair specifies a chain. At prescribed ranks, fill each intervening
segment by sorting its rows separately in increasing order. The two
rows have the same number of labels from each block on this segment,
so the result still satisfies the column condition. This is the
unique filling with no descent in either row inside any segment.
Boolean inversion shows that $p_S^{\cP}(E)$ counts exactly the pairs
in \eqref{eq:cap} satisfying the column condition. This is the usual
Segre counting argument \cite[Theorem~3.1]{StanSegre},
\cite[Theorems~2.7--2.8]{LiSun}. This proves the
upper bound.

Assume now that $S$ is nonempty. If the position bound equals
$C_r(S)$, fix a first row with descent set $S$ and an index $j\in S$.
Such a row is obtained by using increasing runs, with every entry
in an earlier run larger than every entry in a later one. In the
second row take any $j$-set first, sorting each of the two parts.
Every such pair is counted in \eqref{eq:cap}. Thus all $j$-sets
would have the same counts by block. Since $0<j<r$, exchanging a
single label forces one block. As $r\ge2$ this must be a paired type.

\front{Leftmost occurrences}
From now on assume there is a single block. First work in the full
fibre. If $X\subsetneq T$ lies above or at $E$ and $K$ is nonempty
in $T\setminus X$, then $Q_K(X,T)>0$. To see this, order each of
the two rows of remaining positions with members of $K$ first.
Sorting within segments of a chain as above, its first step hits
$K$ exactly when its first strict superset of $X$ hits $K$. This
includes the case of a single segment ending at $T$. Hence
$Q_K(X,T)$ counts pairs with first step hitting $K$ and descent
union exactly the internal selected ranks above $X$, translated
by $\rk(X)$. Indeed, in the inversion by subsets of these ranks,
grouping chains by their first strict superset $Y$ gives exactly
\eqref{eq:hit}. One row containing a member of $K$ can be increasing
throughout, leaving the other row free to realize the required
descent set.

If a retained $X$ in $[E,T)$ fails to be leftmost in $T$, choose
one of least rank. Then $K_X\ne\varnothing$. Up through $X$,
every smaller retained set in this interval is leftmost even
in $T$, hence in any intermediate superset. Thus on $[E,X]$
the matrices $G$ and $Z$ coincide, and $w(E,X)>0$ by the two-row
count, with diagonal value one. Equation~\eqref{eq:loss} gives a
strict loss already in the full fibre. This proves necessity of
the leftmost condition.

\front{The language}
Assume the leftmost condition. For each $I\subseteq S$, chains of
balanced sets from $E$ to $T$ with internal ranks $I$ are in
bijection with full-fibre word faces marked $E$ at these ranks.
Reading and lifting are inverse, since each retained set is
leftmost in every larger set. If all these readings are legal in
$\Lang$, this proves sufficiency by inversion.

Suppose a selected set reads an excluded word. Extend it to a
chain at all ranks in $S$ by adding the two rows independently,
and project to words. Among such $S$-faces marked $E$ which contain
an excluded word, take one, $F$, whose first completion $D$ is
latest in the ambient shelling. We have $\res(D)\subseteq F$ and
$e(D)=E$. For any $j\in S$ we can change just that vertex, still
keeping the mark, by exchanging two first-row positions on
opposite sides of the cut at $j$ in the two adjacent segments.
The word changes because the new set too is leftmost.
If the new face contains an excluded word, its first completion
is earlier by maximality, since two distinct $S$-faces have
different first completions. If it is legal, the common face
with rank $j$ dropped has a legal first completion by
Theorem~\ref{thm:common}. That completion precedes $D$ as well.
Thus every rank in $S$ belongs to $\res(D)$ by \eqref{eq:partition}.
The counted facet $D$ is lost on passing to $\Lang$. By
Proposition~\ref{prop:mark} this makes the inequality strict.

\front{Simultaneous attainment}
In $\cD$ take
\begin{equation}\label{eq:sharp}
 A=U^rD^r,\qquad B=(UD)^{r-1}U(UD)^rD,\qquad
 E=\{1,3,\ldots,4r-1\}.
\end{equation}
Each omitted letter except the last immediately precedes a
retained letter of the opposite kind. Hence every superset of
$E$ is leftmost. Every balanced superset is legal. In the first
part each optional fall follows a retained rise, and in the
second each optional rise precedes a retained fall. Equivalently,
check prefixes up to the $r$th retained rise and suffixes after it.
Thus all nonempty rank sets attain equality. For $S=\varnothing$
equality simply means that $E$ is leftmost, including when $r=1$.
\end{proof}

Suppose equality holds for $S\ne\varnothing$. In the word complex
selected at these same ranks $S$, the faces marked $E$ form a copy
of the $S$-selected order complex of the Boolean Segre square.
Indeed $E$ is the least occurrence and the bijection respects
subfaces. Its reduced homology is a direct summand of that of the
$S$-selected word complex by Proposition~\ref{prop:mark} and
Corollary~\ref{cor:compatible}. The copy need not be induced. In
\eqref{eq:sharp} with $r=3$ and $S=\{1,2\}$, the vertices
$\fl{UDUUUDDD}$ and $\fl{UUDUUDUDDD}$ both have mark $E$, but
the edge between them has mark $\{1,5,6,9,11,12\}$.

\section{Shortest witnesses}\label{sec:short}

We now take the language $\cD$ and a nonempty set
$S\subseteq[r-1]$. By Theorem~\ref{thm:cap} we may assume all
omissions are of one type $U,D$. The following test uses the
two endpoints and the occurrence alone.

\begin{lemma}\label{lem:cuts}
Assume that all letters outside $E$ belong to the paired type
$U,D$. Then $E$ achieves $C_r(S)$ if and only if both tests below hold.
\begin{enumerate}
\item In each gap of $E$, including the initial and final gaps,
the omitted letters are distinct and none equals the next
retained letter, when there is one.
\item At every cut of the upper word let $h$ be the height on this
axis in the retained prefix, $d$ the number of omitted falls on the
left and $u$ the number of omitted rises on the right. Then
\begin{equation}\label{eq:safe}
            \min(j,d)+\min(j,u)\le h+j\qquad(j\in S).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
The first test makes every superset of $E$ leftmost. Conversely
$E$ itself must be leftmost. If a gap has a repeated letter, take
a closest repeated pair. Between its two positions there is at
most one opposite letter. At any rank $j\in S$ we can select the
later position and omit the earlier one and everything between
them, since $1\le j\le r-1$. This gives a balanced set that is
not leftmost. For the second test, choosing $j$ rises and $j$
falls can place at most $\min(j,d)$ new falls and at least
$j-\min(j,u)$ new rises on the left. Both extremes are attained
together. All other coordinates are unchanged.
\end{proof}

Equivalently, let $t=h+r-d-u$ be the upper height at the cut.
Since
\[
      \min(j,d)+\min(j,u)-j=\min(j,d,u,d+u-j),
\]
a cut with $d,u>h$ forbids exactly the ranks $h<j<r-t$.
Other cuts forbid none. Thus, once the first test holds, a
nonempty $S$ gives equality exactly when it avoids all these
intervals. This takes linear time in $|B|$, counting operations
on word indices. Scan the ordered positions and use prefix
counts of $S$ to test each open interval in constant time.

For example, at $A=\fl{UUDUDD}$, $B=\fl{UDUUDDUUDUDD}$ and $E$
the odd positions, the four contributions for
$\varnothing,\{1\},\{2\},\{1,2\}$ are $1,8,7,16$, respectively.
The bounds are $1,8,8,19$. Equality for one set of ranks need
not give equality for all.

\subsection{Counting available gaps}

\begin{proof}[Proof of Theorem~\ref{thm:min}, lower bounds]
Put $n=\rk(A)$, $l=|A|$ and $p=\cnt{A}{U}=\cnt{A}{D}$.
There is no omitted rise in the final gap. Otherwise just after
the last retained position (or at the start if $E$ is empty)
we have $h=0$ and $d\ge r-1$ since at most one fall remains.
Then $u>0$ contradicts \eqref{eq:safe}. Each omitted rise must
therefore precede a distinct retained letter other than $U$.
Thus
\begin{equation}\label{eq:slots}
                      r+p\le l\le 2n .
\end{equation}
With only one paired type $l=n+p$, giving $n\ge r$.

Group each run of omissions with the retained letter that follows
it, leaving the final gap as one more group. Cut immediately
before the group containing the $(r+1)$st omission. There have
been $r-1$ or $r$ omissions, since each group has at most two.
Thus $d\le u\le d+1$. At this cut the upper height is
$t=h+r-u-d$. If the $k$ retained letters on the left contain
$x$ rises and $y$ falls of this type, the first test gives
\[
       r-u\le k-x,\qquad r-d\le (l-k)-(p-y)+1 .
\]
The extra one allows a terminal fall. Adding and using $h=x-y$
gives $r+p+t\le l+1$.

Take $a$ largest in $S\cup\{0\}$ with $a\le d$, and $b$ the next
endpoint in $S\cup\{r\}$. Then $a\le d\le u\le b$. Applying
\eqref{eq:safe} at $a,b$ gives $h\ge a$ and $t\ge r-b$, with the
corresponding inequality automatic at $0$ or $r$. Since $p\ge h$,
the two bounds on $l$ give
\[
        2(r-n)\le r-a,\qquad 2(r-n)\le b+1-a .
\]
Together these yield \eqref{eq:min}.
\end{proof}

\subsection{A binary classification}

At $n=r$ with only $U,D$, no omission is possible before the
initial $U$. Every other gap has at most one omission, so all
$2r$ such gaps have one. Thus $E$ consists of the odd positions,
each retained letter after the first is preceded by its opposite,
and the final letter is an omitted $D$. Conversely this prescription
always produces a Dyck top. It starts with $U$, continues with
two-letter blocks $UD$ or $DU$ and ends in $D$.

Put $J=\max S$. Just before a retained rise with some earlier
retained fall, write $x,y$ for the numbers of earlier retained
rises and falls. Here $d=x$, $u=r-y$ and $h=x-y$, so $d,u>h$ and
$d+u=r+h$. Inequality \eqref{eq:safe} at $J<r$ forces $h\ge J$.
In particular every valley of $A$ has height at least $J$. This
is equivalent to
\begin{equation}\label{eq:catalan}
                   A=U^J C D^J,\qquad C\text{ a Dyck word}.
\end{equation}
Indeed unless $A=U^rD^r$, the first and last valleys force the
outer runs and the minimum between the runs is attained at a
valley. Conversely \eqref{eq:catalan} gives $d\le h$ on the
initial run, $h\ge J$ in the middle and $u\le h$ on the final
run. The tests hold throughout. This proves the asserted
bijection, giving $\Cat_{r-J}$ triples. The count of paths
with this valley restriction also follows from
\cite[Theorem~6.1]{Baril}. Here the extra assertion is the
identification and unique reconstruction of the triples.

\subsection{Using a second height}

\begin{proof}[Proof of Theorem~\ref{thm:min}, construction]
For \emph{any} consecutive $a,b$ as in \eqref{eq:min} set
\[
 m=\min(r,b+1)-a,\quad n=r-\lfloor m/2\rfloor,\quad
 A=U^a(VW)^{n-a}D^a.
\]
Here $V,W$ are the rise and fall of the second type. Put
\[
  L=\max(1,r-b),\qquad z=\ind_{a>0},\qquad
  c=L-z,\qquad k=r-a-c .
\]
The middle has room for groups of $c,k,L-1$ letters in that order.
Indeed $a+L\le r$, $m+a+L=r+1$ and
\[
             c+k+L-1=r-a+L-1\le 2(n-a).
\]

Read $A$ as the retained letters. The table specifies the omitted
letters immediately before each of them. Append one more omitted
$D$ at the end.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Retained letters & Insert before each\\
\midrule
Initial $U$'s & $D$, except before the first\\
First $c$ middle letters & $U$\\
Next $k$ & $UD$\\
Next $L-1$ & $D$\\
Remaining middle letters & nothing\\
Final $D$'s & $U$\\
\bottomrule
\end{tabular}
\end{center}
There are $c+k+a=r$ new rises and $(a-z)+k+L=r$ new falls.
The first test in Lemma~\ref{lem:cuts} holds by inspection.

For the second test, $d\le h$ throughout the initial run and the
first $c$ middle letters. From the end of the group of $k$ letters
onwards, $u\le h$. Either inequality ensures nonnegativity of the
upper height $t=h+r-d-u$ and implies \eqref{eq:safe}. In the
intervening group we have $h=a$. At its start
$t=a+c-(a-z)=L$, and each inserted $UD$ raises the height before
returning to $L$. Thus $t\ge r-b$. For $j\le a$ use $h\ge j$ in
\eqref{eq:safe}, and for $j\ge b$ use $d+u=h+r-t\le h+j$.
This checks all selected ranks. The other height is unaffected by
the insertions. Taking $a,b$ realizing $M$ proves the claim.
\end{proof}

For $S=[r-1]$ this construction has bottom rank $r-1$ and works
for every rank set simultaneously, by the two tests and the
leftmost condition. The minimum for one prescribed rank set can
be smaller. For example, with $r=4$, $S=\{3\}$, $a=0$, $b=3$
the retained word is $\fl{VWVW}$ and the four insertions are
$U,UD,UD,UD$, followed by the final $D$.

\section{Inserting a common period}\label{sec:windows}

We now work in $\cD$ with the endpoints \eqref{eq:window}.
We need a way to move between intervals that respects the choices
of embeddings, even though occurrences are forgotten in the poset.
The empty-column operation in \cite[Lemma~4.1]{LiD} does this for
a particular alternating interior. For general periods we must
control the cuts at \emph{both} ends of each inserted block.

\subsection{Permanent positions}

Call the positions in $E_0$ \emph{permanent}. A cut in the upper
word is specified by the number of positions on its left.
At cut zero or just after a permanent position, insert $W$ into
the upper word and put all its letters into every $E_i$. Each old
word acquires a copy of $W$, at a cut that may depend on the rank.
All prefixes remain legal, since $W\in\cD$. The operation is
reversible when the inserted block and cut are specified.

\begin{lemma}\label{lem:insert}
The enlarged sets are the lift of the enlarged word chain.
The restriction ranks are unchanged. These statements hold also
for deletion of a consecutive permanent copy of $W$ beginning at
such a cut.
\end{lemma}
\begin{proof}
For each old position outside $E_i$, the next match in $E_i$
is unchanged, up to the shift of positions. Indeed, a position to
the left of a positive cut has a retained position between it and
the inserted block. Thus activity is preserved at every level.
This proves the assertion about lifts by Lemma~\ref{lem:greedy}.

All trial steps correspond because no letter of the new block
is added by a step. Their labels and the records agree. If $\ell$
positions of $E_i$ were to the left of the cut, the gap of a trial
position changes by the strictly increasing rule
\[
                 g\longmapsto g+L\ind_{g\ge\ell}.
\]
Relative order within a gap is preserved. By
Corollary~\ref{cor:test} the restriction ranks agree. Deletion
leaves legal words since the block has zero net change in every
coordinate. The same comparisons apply in reverse.
\end{proof}

\subsection{Cuts and reduced chains}

For $0\le i\le t$, let $F_i$ be the upper cut just after the first
$|P|+iL$ permanent letters, with the empty prefix giving cut zero.
Call $i$ \emph{good} if
\[
              F_i=|R|+yL,\qquad 0\le y\le t+e
\]
for some integer $y$. Column $i<t$ consists of the upper
positions in $(F_i,F_{i+1}]$. It is \emph{free} if both $i$
and $i+1$ are good and $F_{i+1}-F_i=L$. Such a column consists
of $L$ consecutive permanent letters spelling $W$. A \emph{seed}
is a facet with no free column.

\begin{lemma}\label{lem:seed}
Every facet is obtained uniquely from a seed and a multiset of
its good indices by inserting a copy at each listed index in
weakly decreasing order. All restriction ranks are inherited
from the seed.
\end{lemma}
\begin{proof}
Insertion at good $i$ gives the correct endpoints for $t+1$.
The old cuts with $h\le i$ stay at $F_h$, and those with $h\ge i$
give $F'_{h+1}=F_h+L$. The two images of $i$ are good. All other
cuts retain their status, since they lie on the same side of the
insertion as the corresponding end of the upper periodic block.
All old columns retain their status, with those at or beyond $i$
shifted one place. The new column $i$ is free. Conversely, deleting
free column $i$ leaves $i$ good, and reverses exactly these changes.
Lemma~\ref{lem:insert} applies in both directions. The lift is
determined by the words, so the index $i$ recovers the absolute
cut for the inverse operation.

Delete the leftmost free column repeatedly, recording its current
index each time. Indices are weakly increasing, as no smaller
column becomes free. Each recorded index stays good during all
subsequent deletions, so is good in the seed. Conversely, whenever
we insert in the specified order the index being used is still
good. The most recently inserted column is the leftmost free one.
This recovers the code and proves uniqueness.
\end{proof}

For example, take $W=\fl{UD}$, $e=2$ and empty ends. The seed
$\fl{UD}\psub\fl{UUDD}\psub\fl{UDUDUD}$ has cuts $0,4$.
Inserting at indices $1,0,0$ gives
\[
   \fl{UDUDUDUD}\psub \fl{UDUDUUDUDD}\psub \fl{UDUDUDUDUDUD}.
\]
The cuts are now $0,2,4,8,10$. The free columns are $0,1,3$,
but the successive deletion indices are $0,0,1$.

\begin{proof}[Proof of Theorem~\ref{thm:series}]
Let $c_{S,j,b}$ count seeds at parameter $j$ with $b$ good cuts and
restriction ranks $S$. By Lemma~\ref{lem:seed}, each good cut
accepts an arbitrary number of copies independently, giving the
summands of \eqref{eq:series}. A seed with no good cut contributes
only at $t=j$.

To bound $j$, note that each column uses at least $L$ positions.
At most $K$ columns use more, since each of these contains a
different nonpermanent position. Any remaining column wholly
inside the upper periodic block spells $W$ consecutively. A shift
fixing $W$ must be trivial by primitivity, so the column would
be free. Thus the remaining columns each use at least one of the
$|R|+|V|$ outside positions. This proves $j\le J$.
At successive good cuts of a seed the offsets $y-i$ strictly
increase. Equality would make every intervening column free.
Each unit of increase costs $L$ nonpermanent positions, giving
$(b-1)L\le K$.

For $t=s+x$ only terms with $b>0$ remain. Each seed contributes
\begin{equation}\label{eq:vand}
 \binom{s+x-j+b-1}{b-1}
       =\sum_{k=0}^{b-1}\binom{s-j+b-1}{b-1-k}\binom{x}{k}.
\end{equation}
Summing over restriction ranks contained in $S$ proves the
assertion for $f_S$. For the stated pure powers every positive
cut ends with the unique last letter of $W$, so all cuts are good.
Then $b=j+1$, $j\le e$, and each seed contributes $\binom{t}{j}$
for all $t\ge0$, including $t<j$.
\end{proof}

The alternating interior of \cite[Theorem~1.2]{LiD} also works
from zero. Set $W=\fl{UD}$, $P=R=\fl U$, $Q=V=\fl D$. Every
nonempty Dyck word starts with a rise, so successive leftmost
embeddings force $F_0=1$. Each cut of positive index ends at a fall, with
at least one later fall reserved for $Q$. It therefore has the
form $1+2y$. Again all cuts are good and $b=j+1$, $j\le e$.

The shift in \eqref{eq:vand} gives a useful extra constraint.
For a nonzero polynomial of degree $D$ so obtained, let $a_k$ be
its coefficient of $\binom{x}{k}$. Then $a_D$ counts precisely
the contributing seeds with $b=D+1$, and
\begin{equation}\label{eq:strict}
           a_k\ \ge\ \binom{D+1}{k+1}a_D\qquad(0\le k\le D),
\end{equation}
since $s-j\ge1$. The ordinary leading coefficient is $a_D/D!$.
In particular every nonconstant such count increases at every
integer step from $s$ on.

\subsection{Intrinsic coefficients and simultaneous height tests}
The expression of a rational function as in \eqref{eq:series}
need not be unique. The particular coefficients we use have an
intrinsic description. At parameter $j$ let $F_{S,j,b}$ count
faces of ranks $S$ whose mark has no free column and exactly $b$
good cuts. By Proposition~\ref{prop:mark}, this is a condition on
the first completion that can be checked on the face itself.
Consequently
\begin{equation}\label{eq:intrinsic}
 F_{S,j,b}=\sum_{I\subseteq S}c_{I,j,b},\qquad
 c_{S,j,b}=\sum_{I\subseteq S}(-1)^{|S|-|I|}F_{I,j,b}.
\end{equation}
In particular the coefficients are independent of the priority
conventions. One can operate directly on face lifts to count $f_S$.
It is the common shelling that gives nonnegativity after inversion
even within each class of marks.

For a vector $\mathbf a$ of nonnegative integers relax the prefix
bounds to $\delta_i\ge-a_i$ and write $h_S(t;\mathbf a)$ for the
resulting flag number. The endpoints in \eqref{eq:window} satisfy
the original bounds. For a finite set $I$ of distinct coordinates
with $a_i>0$ for $i\in I$, put
\[
 \nabla_I h_S(t;\mathbf a)
   =\sum_{J'\subseteq I}(-1)^{|J'|}
               h_S(t;\mathbf a-\ind_{J'}).
\]
Here $\ind_{J'}$ is the indicator vector of $J'$.

\begin{theorem}\label{thm:joint}
The series and nonnegativity conclusions of
Theorem~\ref{thm:series} for $h_S$ hold for $\nabla_I h_S$ with
the same bounds, including the pure-power assertion from $t=0$
when the last letter is unique.
\end{theorem}
\begin{proof}
In the full fibre let $v_i(D)$ be the largest deficit $-\delta_i$
over prefixes of all words of the facet $D$, including the empty
prefix and both endpoints. The relaxed languages are admissible
by the cut argument of Section~\ref{sec:inherit}. By
Theorem~\ref{thm:common}, $D$ survives precisely for
$\mathbf v(D)\le\mathbf a$, with unchanged restriction face.
In particular $\mathbf v(D)$ can be read on that face together
with the endpoints. Different vertices can realize the maxima
in different coordinates.

Inclusion-exclusion now counts exactly the facets with
$D^*=S$, $\mathbf v(D)\le\mathbf a$ and $v_i(D)=a_i$ for $i\in I$.
These conditions persist in Lemma~\ref{lem:seed}. Inserting $W$
changes no old prefix height after the insertion and the new
prefixes within the block stay at or above the height at the cut
on every axis. Thus all deficits are preserved, also under inverse
deletion. Counting the seeds satisfying the displayed conditions
proves the theorem.
\end{proof}

We take only one difference in each chosen coordinate. When
$S\ne\varnothing$, these differences count exactly the sphere
summands of Corollary~\ref{cor:compatible} lost upon tightening
\emph{any one} of the specified bounds by a unit.

\subsection{Transport of the relative kernels}\label{sec:transport}

The preceding proof follows a mark attached to a word face.
In \eqref{eq:loss} we also need occurrences $E$ which may never
be marks. We first check the effect of insertion at a fixed $E$.

\begin{lemma}\label{lem:commute}
Fix $A\psub B$ in $\cD$, an occurrence $E$ of $A$ in $B$, and a set $S$
of relative interior ranks.
In the height languages above, insert any word of $\cD$ at cut
zero or just after a position of $E$, including the new positions
in every set containing $E$. Let $\iota$ denote this operation.
It identifies the two position intervals and, in relative ranks,
\[
                         N'_{J'}\iota=\iota N_J
\]
for corresponding initial segments, with $\iota(0)=0$.
It therefore identifies the filtered comparisons of
Theorem~\ref{thm:lift}, including the individual step kernels.
\end{lemma}
\begin{proof}
Every set above the new bottom contains the block, so deletion
is inverse. Prefix deficits are unchanged and all ranks shift
equally. Position tuples of equal rank retain their lexicographic
order, even for different lengths. Neither set can properly
contain the other, and the first position of their symmetric
difference just shifts. The argument of Lemma~\ref{lem:insert}
shows that each leftmost test is unchanged.

A further point is needed for a chain that has to be re-embedded.
Suppose the result is nonzero. At every level the new tuple is
componentwise at most the old. Moreover every permanent position
$p$ has the same index in each level as before.
Indeed the increasing maps on indices from each row to its
parent can only decrease, since the old embedding still fits
the same parent word. Compose these maps starting at the
index of $p$ in $E$. If its index in some row decreased from
$t$ to $s$, the new and old tuples $Y,X$ there would satisfy
\[
                      p=Y_s\le X_s<X_t=p.
\]
Thus inserting in the normalized result gives exactly the
prescribed new readings at all levels. They pass the same
leftmost tests, hence form the new normalized result. Conversely,
if the enlarged normalization survives, apply the index assertion
to the whole inserted block and delete it. This proves the
identity, including erasures. Apply it to $C-N_J C$ for the
assertion on kernels. It also identifies the cellular maps in
Theorem~\ref{thm:pinch} before passing to homotopy.
\end{proof}

\front{Why the cut matters}
In neutral letters take $[a,aabd]$, $E=2$ and $S=\{1,2\}$.
The position complex is a hexagon. Every word in the interval
starts with $a$, so every face has mark $1$. The kernel has rank
one. Insert $c$ just before position $2$ of the top, hence at the
start of the bottom. The new interval is $[ca,acabd]$ with
$E'=23$. Every superset of $23$ is leftmost for its reading,
since the unique $c$ forces the following $a$ and both remaining
letters are distinct. The position complex is still a hexagon,
but the kernel is zero. The upper cut was after an unmarked letter.

The relative quotient matters. For neutral letters in
$[a,ababa]$, take $E=3$. The faces $ba<aba$ and $aba<baba$
both have mark $E$, but their lifts use $123$ and $345$,
respectively, for $aba$. Inserting $c$ after position $3$
gives $abac$ and $acba$. There is no single map on these word
vertices. The vertex $aba$ alone is erased in the relative
quotient. Nor does insertion preserve the kernel of ordinary
reading before taking the quotient. In $[a,aaa]$ with $E=2$
the difference $12-23$ reads as zero. Inserting $b$ after
position $2$ gives $aab-aba$ in $[ab,aaba]$. This is a
nonzero reduced zero-cycle, but both terms have earlier mark
$13$ and vanish at the new $E$.

For each $E$ put
\[
 D_S(E;\mathbf a)=p^{\cP_{\Lang}}_S(E)-h_S(E),\qquad
 D_S(t;\mathbf a)=\sum_E D_S(E;\mathbf a)
\]
in the language at heights $\mathbf a$, using all occurrences
in \eqref{eq:window}. An empty sum is zero.
Both endpoints belong to $\cD$, so all the height relaxations
being compared retain them. For $S=\varnothing$ the position
flag number is one and $h_S(E)$ indicates the direct leftmost
occurrence. The loss is the complementary indicator, with zero
mixed difference for nonempty $I$.

\begin{theorem}[The series for kernel ranks]\label{thm:lossseries}
Every mixed difference $\nabla_I$ as in Theorem~\ref{thm:joint}
is nonnegative on each term on the right of \eqref{eq:loss},
taking an absent set to contribute zero. In particular it is
nonnegative on $D_S(E;\mathbf a)$. For $\nabla_I D_S(t;\mathbf a)$
the series has the form \eqref{eq:series}, with the same support
bounds, shifted binomial positivity and pure power specialization
as in Theorem~\ref{thm:series}. Its coefficients are the weighted
sums over occurrences in \eqref{eq:seedloss}.
\end{theorem}
\begin{proof}
For $h_S(E)$ use Proposition~\ref{prop:mark} in the deficit
argument above. For the term at $X$ index the factors by
the homology facets in Theorem~\ref{thm:lift}. Include the
condition on $B[X]$. Each pair of indices occurs on a principal
upper set of height vectors, by Remark~\ref{rem:splits}, or
directly by taking the maximum deficits of all the readings.
Its indicator contributes one to the difference exactly when
present at $\mathbf a$ and absent upon decreasing any one
specified coordinate. In particular if $\mathcal N_{j}$ is the kernel
on top homology up to and including step $j$, the difference
at this step is the rank of the free abelian group
\[
 \mathcal N_j(\mathbf a)\Big/
 \Big(\mathcal N_{j-1}(\mathbf a)+\sum_{i\in I}
                 \mathcal N_j(\mathbf a-\ind_{\{i\}})\Big).
\]
Indeed the simultaneous splittings give a common basis adapted
to all the indicated subgroups.

The good cuts and free columns are defined for any $E$. Write
$\cE_{j,b}$ for the occurrences at parameter $j$ with no free
column and $b$ good cuts. Lemma~\ref{lem:seed} and both bounds
in its application use only these positions, once the occurrence
is specified. Thus the same multiset code works for \emph{all}
occurrences. Lemma~\ref{lem:commute} preserves the weight at
every height. The coefficients of \eqref{eq:series} for $h_S$
and the analogous ones for the loss difference are respectively
\begin{equation}\label{eq:seedloss}
   c_{S,j,b}=\sum_{E\in\cE_{j,b}}h_S(E),\qquad
   \sum_{E\in\cE_{j,b}}\nabla_I D_S(E;\mathbf a).
\end{equation}
The pure-power argument for a unique last letter also uses
only the positions.
\end{proof}

Two limitations are visible in small examples. In the framed
alternating case $[UD,UUDD]$ at $t=0$, occurrences $23,24$
do not have $F_0=1$. The earlier argument for marks does not
extend to them. Also, with empty bottom, $B=(UD)^3$ and
$S=\{1\}$, the losses at bounds $0,1,2$ are $5,7,7$. A second
difference on the same axis can be negative.

The denominators themselves are familiar. Filling $b$ gaps is
the monomial count of \cite[Remark~7.1.3]{Sam}. Since $b\le j+1$,
multiplication by $z$ turns each factor $z^j/(1-z)^b$ into
the series of a constraint word with $b$ free slots and
$j+1-b$ fixed ones in \cite[\S4.4 and Proposition~12.11]{Gunt}.
Here the content is the reversible code and the invariants
it transports. We do not require a module structure on the
original word intervals.

\subsection{One period of slack}\label{sec:distinct}

Suppose each letter in $W$ occurs just once. Each type contributes
one unit of rank. Write $q=\rk(W)\ge1$. Let $\beta_q(S)$ count
permutations of $[q]$ with descent set $S$, and $\gamma_q(S)$
those among them whose first entry is different from $1$.

\begin{proposition}\label{prop:cross}
In $[W^t,W^{t+1}]$ the direct leftmost occurrence contributes
$\beta_q(S)$ to $h_S$ and every other occurrence contributes
$\gamma_q(S)$. In particular,
\[
       h_S(t)=\beta_q(S)+tL\gamma_q(S),\qquad
       (-1)^q\mu(W^t,W^{t+1})=1+tL\quad(q\ge2).
\]
\end{proposition}
\begin{proof}
In any occurrence of $W^t$ its $k$th letter matches position $k$
or $k+L$. The displacement is nondecreasing, so the omitted
positions form one length-$L$ window. Conversely, deleting any such
window works. The last of the $tL+1$ windows gives the direct
leftmost occurrence.

Fix a window and denote the occurrence by $E$. The balanced sets
containing $E$ form a Boolean lattice on the $q$ types. All their
readings are legal. Each paired projection omits either nothing
or two consecutive opposite letters in $(UD)^{t+1}$. Each
neutral type omits at most one letter, with no height constraint.
Every strict superset of $E$ is leftmost in the top. Indeed inside
the window letters are distinct. When the window is nonterminal,
the next letter after it repeats the \emph{first} letter of the
window, which is either retained or separated from that next
letter by a retained position. Such a strict superset is
then leftmost also in every larger set. The only comparison
left is the first step out of $E$.

For the last window, $E$ itself is leftmost as well. For any
other window, $E$ is leftmost in a larger set precisely when that
set omits the first window position. Thus a marked face corresponds
to an ordered partition of the types, restored in blocks at the
prescribed ranks and finally at the top. Only in the nonterminal
case is there a condition, namely that the first block avoid
the type of the first window letter. Give that type label $1$.
Sorting the blocks increasingly gives exactly the permutations
with descent set contained in $S$, with first entry different
from $1$ in the nonterminal case. Boolean inversion proves the
assertion, including $S=\varnothing$. The decreasing permutation
is the only one with every descent and starts above $1$ for $q\ge2$.
\end{proof}

The unrestricted permutation count is classical
\cite[Theorem~3.1]{StanSegre}. With only neutral letters, the
Möbius formula also follows from Björner's normal embeddings
\cite{Bjorner}, \cite[Theorem~4.2]{McNS}. Distinctness matters even for a
primitive word with a unique last letter. For neutral
$W=\fl{HHJ}$ there are seven occurrences of $W$ in $W^2$,
one ending at the first $\fl J$ and six at the last. A normal
embedding must use the second $\fl H$ in both runs. Thus
$-\mu(W,W^2)=1$, whereas $1+L=4$.

For $W=\fl{UVDWH}$ the two pairs are $(\fl U,\fl D)$ and
$(\fl V,\fl W)$. At ranks $\{1\},\{2\},\{1,2\}$ respectively we
get $2+10t,2+5t,1+5t$ for $h$, giving the graph in the introduction.
All three projected intervals have two elements. Even the number
of circles in their product would therefore miss every term
arising from a slide.

\subsection{Two interleavings with different answers}\label{sec:crossing}

In Proposition~\ref{prop:cross} only $L$ and $q$ enter. Already
at $e=2$ the order of the letters matters. Take the two periods
$\fl{UVDW}$ and $\fl{UDVW}$, with independent pairs $UD,VW$.
Their projections agree. Set $S=\{1,2,3\}$ and abbreviate
$M_{ab}=h_S(t;(a,b))$ for the two prefix bounds, so $M_{00}$
is the Möbius number in $\cD$ by Corollary~\ref{cor:sign}.
Let $N=M_{11}-M_{10}-M_{01}+M_{00}$.
Theorems~\ref{thm:series} and~\ref{thm:joint} give degree at most
two from zero for both quantities. Thus the following table
determines them completely.
\begin{center}\small
\begin{tabular}{@{}lrrr@{\quad}l@{}}
\toprule
Period and statistic & $t=0$ & $t=1$ & $t=2$ & All $t\ge0$\\
\midrule
$\fl{UVDW}$, $M_{00}$ & 4&71&200& $4+67t+62\binom t2$\\
$\fl{UDVW}$, $M_{00}$ & 4&63&184& $4+59t+62\binom t2$\\
$\fl{UVDW}$, $N$ & 1&10&33& $1+9t+14\binom t2$\\
$\fl{UDVW}$, $N$ & 1&12&37& $1+11t+14\binom t2$\\
\bottomrule
\end{tabular}
\end{center}
For each entry, list the distinct balanced subsequences of
$W^{t+2}$ containing $W^t$. Filter by each pair of height bounds
and apply the recurrence in \eqref{eq:flags}. The largest top
has $16$ letters. For example, at $t=1$, both periods give
$M_{11}=131$. The two one-coordinate relaxations each give $96$
for the first period and $91$ for the second. Interleaving the
two pairs raises $M_{00}$ by $8t$ and lowers $N$ by $2t$.

One can also separate the gains on positions from those on
words. Now take $S=\{1,3\}$ and the mixed difference at $(1,1)$
on both coordinates. Count each position chain once for each
bottom occurrence contained in it. The coefficients in the
basis $1,t,\binom t2$ are
\begin{center}\small
\begin{tabular}{@{}lccc@{}}
\toprule
Period & Positions & Words & Kernel\\
\midrule
$\fl{UVDW}$ & $2,18,32$ & $2,14,18$ & $0,4,14$\\
$\fl{UDVW}$ & $2,24,32$ & $2,16,18$ & $0,8,14$\\
\bottomrule
\end{tabular}
\end{center}
Indeed each of the two ranks alone can have a deficit on only
one axis. Thus count just the pairs of sets, or of distinct
readings, with unit deficits on opposite axes for $t=0,1,2$,
using Theorem~\ref{thm:lossseries}. For example, take the first
period at $t=1$ and $E=\{1,2,3,8\}$. There are two qualifying
position chains $X<Y$. The pair $(X\setminus E,T\setminus Y)$
is either $(\{4,10\},\{5,11\})$ or $(\{7,9\},\{6,12\})$.
The first chain reads with mark $\{1,2,3,4\}$, the second with
mark $E$. This occurrence contributes one to the mixed loss.

\subsection{Finite computations with a proved stopping point}

When the last letter is unique, the pure-power formula requires
just the values at $0,\ldots,e$. For $W=\fl{UHD}$ and $e=2$ the
three pairs of ranks have the same degree but different leading
coefficients.
\begin{center}
\begin{tabular}{@{}lrrrl@{}}
\toprule
$S$ & $f_S(0)$ & $f_S(1)$ & $f_S(2)$ & $f_S(t)$\\
\midrule
$\{1,2\}$ &8&55&140& $8+47t+38\binom t2$\\
$\{1,3\}$ &10&55&134& $10+45t+34\binom t2$\\
$\{2,3\}$ &14&55&126& $14+41t+30\binom t2$\\
\bottomrule
\end{tabular}
\end{center}
To reproduce the table, take the subsequences of $W^{t+2}$,
keeping each distinct legal word above $W^t$ once. Count
comparable pairs in the specified layers. The largest upper word
in the calculation has length $12$.

The starting point does matter. For $W=\fl{UUDUDD}$ and $e=1$,
the first four values of $h_{\{1\}}$ are $0,9,19,29$. They can
be checked by counting distinct legal words remaining after
deleting two rises and two falls and testing containment of
$W^t$, then subtracting one. The third forward difference is
negative. Even for pure powers an expansion with nonnegative
binomial coefficients from zero need not exist.

\section{Degrees of flag numbers}\label{sec:degree}

There are two obstructions to a high degree. One comes from
the ends of the words, the other from a long stretch of ranks
at which the chain is required to be normal. We will construct
chains attaining the smaller of the resulting bounds.
Throughout this section put $w=\rk(W)$. In the alternating case
a long repeated middle with bounded ends was used to count
individual layers in \cite[Lemma~7.4]{LiD}. For the interval
from $\up(\up\dn)^t\dn$ to $\up(\up\dn)^{t+r}\dn$ and a
single rank $i$, the degree $2\min(i,r-i)$ already follows
from the exact count in \cite[Proposition~6.1]{LiD}. We first determine
how much of a periodic middle these ends can absorb.

\subsection{Two tests at the ends}

Define integers, allowing the value $+\infty$ for an empty set,
by
\begin{align*}
 \alpha&=\min\{y-i:PW^i\sub RW^y,\ i,y\ge0\},\\
 \beta&=\min\{z-j:W^jQ\sub W^zV,\ j,z\ge0\}.
\end{align*}
Length bounds these differences from below. One may cancel an
identical suffix from both words in a subword comparison, by
matching it as late as possible. The same holds for a prefix.
Thus the two tests are equivalent to $y-i\ge\alpha$ and
$z-j\ge\beta$, respectively. For example, if $P\sub R$,
then $-\alpha$ is the largest $i$ with $PW^i\sub R$. Otherwise
one only has to try $P\sub RW^y$ up to $y=|P|$, since a matching
uses letters in at most $|P|$ blocks.

\begin{lemma}\label{lem:ends}
For every $t\ge s$ and $k\ge0$,
\[
          A_{t+k}\sub B_t\quad\Longleftrightarrow\quad
                      \alpha+\beta+k\le e .
\]
In particular, when defined, $d=e-\alpha-\beta$ and $dw\le r$.
\end{lemma}
\begin{proof}
In any occurrence of $A_{t+k}$ there is a good cut, using
$PW^k$ for the lower prefix. Indeed the proof of the bound
$j\le J$ in Theorem~\ref{thm:series} applies to any occurrence,
and the number of missed letters does not increase.
If there are $i$ lower periods to the left of this cut
\emph{including} the $k$ extra ones, and $y$ upper periods,
the two tests give
\[
             \alpha\le y-i\le e-k-\beta .
\]

Conversely write $a_\pm=\max(0,\pm a)$ and set
\begin{equation}\label{eq:frame}
\begin{aligned}
 L_0&=PW^{\alpha_-}, & L_1&=RW^{\alpha_+},\\
 R_0&=W^{\beta_-}Q, & R_1&=W^{\beta_+}V .
\end{aligned}
\end{equation}
Then $L_0\sub L_1$, $R_0\sub R_1$. With $n=t-\alpha_--\beta_-$
we have
\[
        A_{t+k}=L_0 W^{n+k}R_0,\qquad
        B_t=L_1 W^{n+e-\alpha-\beta}R_1.
\]
Here $n\ge0$, since $L(\alpha_-+\beta_-)\le|R|+|V|$.
This gives the occurrence. Rank monotonicity gives $dw\le r$.
\end{proof}

Even the last index before $s$ can be exceptional. Take two
neutrals $a,b$, $W=ababa$, $P=ab$, $Q=ba$, $R=V=\eps$ and $e=1$.
Then $s=2$, $\alpha=\beta=1$. Deleting the middle $a$ at $t=0$,
or one of the two central $a$'s at $t=1$, gives the lower word
from the upper. At every $t\ge2$ the words are incomparable.

\subsection{Charging the gaps}

Assume $A_s\sub B_s$. In a seed, every good cut has offset
in $[\alpha,e-\beta]$, by the first part of the proof of
Lemma~\ref{lem:ends} with $k=0$. This holds at any parameter.
Consequently $b-1\le d$.

We adapt the count of positions outside a longest gap in
\cite[Proposition~8.1]{LiD}. Suppose a seed has restriction
ranks contained in $S$. Take
consecutive $a,a'$ in $\{0,r\}\cup S$ at distance $g=g(S)$.
The facet is first for its face on $S$, by \eqref{eq:partition},
so $E_a$ is leftmost in $E_{a'}$ by Lemma~\ref{lem:alignment}.
After each good cut except the last, consider the column up to
the \emph{next permanent cut} $F_{i+1}$, even if that cut is bad.
It lies between the chosen good cut and the next good cut,
so is entirely inside the upper periodic block. It starts with
$W$ and has length strictly larger than $L$. Its permanent letters also
spell $W$. If all its nonpermanent positions were added between
$a$ and $a'$, then $E_{a'}$ would contain the entire column
and $E_a$ just its permanent letters there. Greedy matching would
take its first $L$ letters, contradicting the location of its last
permanent letter. Each column considered therefore uses a position
added outside that stretch. The columns are disjoint. A step
supplies at most $m$ such positions, since for a neutral period
only a neutral step can contribute. Hence
\begin{equation}\label{eq:cost}
                   b-1\le \min\{d,m(r-g)\}=c(S).
\end{equation}
This proves the upper bounds for $h_S$ and $f_S$.

Exactness for $h_S$ would require control of the entire restriction
set. For example let $W=\fl{UaaaD}$ with $a$ neutral and take
pure powers with $e=1$. Ordering rank sets by the integer
$\sum_{i\in S}2^{i-1}$, direct counting as above gives
\[
\begin{aligned}
      f(0)&=(1,2,2,3,2,3,3,4),\\
      f(1)&=(1,7,6,14,5,13,11,21).
\end{aligned}
\]
All entries are affine for $t\ge0$ by Theorem~\ref{thm:series}.
Thus the number of facets is $4+17t$, while the full flag
$h$-number vanishes identically.

\subsection{Recovering marked copies}\label{sec:marks}

The following construction will give the matching lower bounds.
Fix $1\le c\le d$. In \eqref{eq:frame} absorb $d-c$ of the upper
periods into the left end. Put $L'_1=L_1W^{d-c}$, so the endpoints read
\[
             L_0 W^n R_0,\qquad L'_1 W^{n+c} R_1.
\]
The two \emph{frames} $L_0R_0,L'_1R_1$ belong to $\cD$ and
differ in rank by $r-cw$. Fix separate embeddings of the left
and right ends. Fill out that occurrence one rank at a time, using
extreme additions as in Section~\ref{sec:inherit}. This gives a
chain of frames of all ranks in between, each with a cut inherited
from $L'_1\,|\,R_1$. Both sides are nested separately. Here the
ability to refine a \emph{given occurrence} matters.

Mark $c$ of the $n$ lower copies of $W$. Immediately before the
$j$th marked copy insert a fixed subword $Z_j\sub W$. If the
concatenation of these fragments belongs to $\cD$, the resulting
middle word is legal, since whole periods can be inserted anywhere.
Place it in a fixed frame at its cut. The result lies in the given
interval. We may do this in several rows at once, using nested
frames and nested fragments at each mark, to obtain a chain.
Fix $n,c$, both ends in every row and the fragment at each
ordinal $j$ in each row. Only the locations of the marks vary.

\begin{lemma}\label{lem:read}
If for each mark some row has a nonempty proper fragment there,
the tuple of resulting words determines the marks.
\end{lemma}
\begin{proof}
Cancel the fixed ends in each row. Compare two choices at the first
copy marked by just one of them. In a row witnessing this mark,
the first continuation starts with $ZW$ for a fragment of length
$0<p<L$, while the other starts with $W$. Equality would imply
$Z$ is the length-$p$ prefix of $W$. Both choices have the same number of marks
before this copy and the same total $c$. Thus the other choice
still has a later mark of this ordinal with this same $Z$.
Its next $p$ letters after $W$ start either an unmarked copy or
that $Z$. In either case they spell $Z$. Thus $ZW=WZ$, contradicting primitivity.
\end{proof}

Whenever the rows so constructed have ranks in $S$, we obtain at
least $\binom n c$ chains on $S$ by refinement. Two resulting
chains can be told apart at the specified ranks. As $n$ differs
from $t$ by a constant, this proves degree at least $c$.

\subsection{Periods of rank at least two}

Take $w\ge2$ and $c=c(S)$. For $c=0$ the upper bound is exact
since a saturated chain exists. Otherwise $2c\le cw\le r$.
Let $v=\lceil c/m\rceil$. We show how to display all $c$ marks
using at most two selected ranks.

First suppose that $v\le i\le r-v$ for some $i\in S$.
Choose $\ell$ with
\[
           v\le\ell\le cw-v,\qquad 0\le i-\ell\le r-cw .
\]
The two ranges intersect by the bounds on $i$. Use the frame
after $i-\ell$ additions. We need $c$ proper nonempty fragments
whose concatenation is legal and has rank $\ell$.
\begin{itemize}
\item If $c\le\ell\le c(w-1)$, split $\ell$ into $c$ parts between
$1$ and $w-1$. Take words at these ranks in $[\eps,W]$.
\item If $\ell<c$ then $m=2$. Use $c-\ell$ pairs of fragments,
each consisting of a single rise and then a single fall of the
same type, followed by $2\ell-c$ fragments of rank one.
\item If $\ell>c(w-1)$ then again $m=2$. Put $p=\ell-c(w-1)$.
Use $p$ pairs of fragments, each made by deleting a fall from
one copy of $W$ and a rise of the same type from the next.
This raises the intervening heights, so the pair is legal.
Finish with $c-2p$ fragments of rank $w-1$.
\end{itemize}
The range of $\ell$ makes all multiplicities nonnegative.
Lemma~\ref{lem:read} applies.

Otherwise take the last $a<v$ and first $b>r-v$ in
$\{0,r\}\cup S$. Put $u=r-b$. These are the ends of a gap, so
\[
               a,u<v,\qquad c\le m(r-g)\le m(a+u).
\]
In particular both $a,b$ are internal. Use the bottom and top
frames and make two rows of fragments, of ranks $a$ and $cw-u$.

For $m=2$ we have $a+u<c$. Choose $0\le p\le a$, $0\le q\le u$
with $p+q=c-a-u$. At the first $a+p$ marks take $p$ pairs of
single letters as above and $a-p$ rank-one fragments below, and
full periods above. At the other $u+q$ marks take empty fragments
below, and $q$ pairs obtained by deleting a fall and a rise and
$u-q$ fragments of rank $w-1$ above.

For $m=1$ all letters are neutral. Take $X,Y$ to be the prefixes
of $W$ of lengths $1,w-1$. Use the following pairs of lower and
upper fragments with multiplicities given by the exponents.
\[
       (X,W)^{c-u},\qquad (X,Y)^{a+u-c},\qquad
       (\eps,Y)^{c-a}.
\]
In either case the rows are nested, have the required ranks and
show every mark. This completes the proof for $f_S$ when $w\ge2$.
The closed size is $2+\sum_{i=1}^{r-1}f_{\{i\}}$. If $d>0$,
rank $d$ already gives degree $d$, since $2d\le r$.

\section{Unit periods and stabilization}\label{sec:unit}

There are only two legal periods of rank one, up to choice of
type. A neutral letter has no proper nonempty fragment. For a
pair $\fl{UD}$ every such fragment is unbalanced. The latter
obstruction accounts for the following parity condition.

\begin{proposition}[Periods of rank one]\label{prop:unit}
Assume $A_s\sub B_s$ and use \eqref{eq:degree} to define $c(S)$.
If $W$ is a neutral letter all the degrees for $f$ and size are
zero. If $W=\up_i\dn_i$, put
$N=\cnt{RV}{\up_i}+e-\cnt{PQ}{\up_i}$.
The degree for $f_S$ is $c(S)$, reduced by one precisely when
\[
 c(S)\text{ is odd},\quad N=d,\quad
           \text{and}\quad (d=1\ \text{or}\ |S|\le1).
\]
The degree for size is $d$, reduced by one precisely when $N=d$
is odd.
\end{proposition}

The proof in Appendix~\ref{app:unit} counts the available
rises and falls separately on each side of a selected rank.
For an odd number of marked copies, a missing letter can
come from an end when $N>d$. To see the distinction, take
$A_t=(UD)^t$. Both $H(UD)^{t+1}$ and $U(UD)^{t+1}D$ give
$r=2,d=1$. For the first top, $N=1$ and the middle words
are $H(UD)^t,(UD)^{t+1}$. For the second, $N=2$ and
$U(UD)^iD(UD)^{t-i}$ for $1\le i\le t$ already give
$t$ different middle words.

Now take pure powers of $\fl{UD}$ and $e=2j+1$ with
$j\ge1$. The two adjacent ranks $S=\{j,j+1\}$ already give
$\deg h_S=e$. Indeed $d=N=r=e$ and $g(S)=j$, so $f_S$ has degree
$e$, whereas all proper subsets have degrees at most $e-1$.
The entire closed interval has size of degree $e-1$.

\subsection{Isomorphisms in the constant cases}\label{sec:iso}

It remains to prove the rigidity assertion. Strict growth in
positive degree follows from \eqref{eq:strict}. We give actual
order isomorphisms for all the other cases. For permutation intervals,
\cite[Theorem~6.1 and Proposition~6.2]{McNSperm} gives a conditional
one-step isomorphism under direct sums and stabilization under
repeated common singleton prefixes. Here the new block is internal,
and positions can match across its boundaries.

\front{No extra period fits}
Suppose $d=0$. We locate one common occurrence of a full period
in \emph{all} embeddings of $A_t$ in $B_t$, for $t\ge s$.
Use the cuts $F_i$ of any such embedding and write
\[
             \delta_i=F_i-|P|-iL.
\]
These are nondecreasing integers between $0$ and $K$.
Take the first $i+1$ with $|R|+\delta_{i+1}<i+1$. It exists
since $t\ge s$, and
\[
                 i=|R|+\delta_i=|R|+\delta_{i+1}.
\]
Column $i$ is consecutive, starts after at least $|R|$ letters,
and leaves at least $|V|$ letters after it since
$i\le |R|+K$. By primitivity its starting cut is good. Its
offset is necessarily $\alpha$, since $d=0$. Thus
\[
          \delta_i=|R|-|P|+\alpha L
\]
is fixed, and so are $i$ and $F_i$, independently of the
embedding and of $t$.

For $A_t\sub X\sub B_t$, compose any two embeddings. The same
lower block must also be consecutive in $X$. Its location in
$X$ is independent of the inner embedding by keeping the outer
one fixed, since the latter is injective. This defines a cut in
each $X$. Insert $W$ there. In the new interval the same
calculation fixes the same lower and upper cuts, so deletion of
the designated copy is inverse to insertion. Both maps preserve
the order by using nested embeddings for any comparable pair.

\front{Sliding a block}
For the two remaining cases we use a word comparison. Suppose
$W$ starts with a letter $a$ occurring only once in $W$,
$\cnt{L'}a=\cnt{M}a$, $\cnt{R'}a=\cnt{N'}a$ and $k>0$.
Then
\begin{equation}\label{eq:slide}
 L'W^k R'\sub MW^l N'
 \quad\Longleftrightarrow\quad
 \begin{gathered}
  l=i+k+j\text{ for some }i,j\ge0,\\
  L'\sub MW^i,\qquad R'\sub W^jN'.
 \end{gathered}
\end{equation}
In an embedding, count the $a$'s read on completing $L'$ as
$\cnt{M}a+i$. The remaining $a$'s force $i+k\le l$.
The consumed prefix ends by the end of $MW^i$, with no $a$
between its end and this boundary. The next required letter
is $a$. We can disregard that intervening part and cancel
$W^k$ from the remaining comparison. The converse is immediate.
Consequently increasing both exponents by one preserves and
reflects comparability.

Let $\pi$ delete all letters outside the alphabet of $W$. Suppose
the upper word is $MW^lN'$ and all words $X$ in the interval
satisfy $\pi X=(\pi M)W^k(\pi N')$ for some $k>0$.
There is then an actual splitting
\[
            X=L'W^k R',\qquad \pi L'=\pi M,\quad \pi R'=\pi N'.
\]
Indeed split an occurrence of $X$ in the three upper parts as
$A,Z,B$. The word $\pi A$ is a prefix of $\pi M$ by its length,
and $\pi B$ a suffix of $\pi N'$. Since $Z=\pi Z$, it consists of
the missing part of $\pi M$, then $W^k$, then the missing part
of $\pi N'$.

In such splittings increase $k$ by one. Formula~\eqref{eq:slide}
applied to two splittings of one word keeps the two images
comparable in both directions, hence equal. Comparing with the
enlarged endpoints puts the image in the next interval. If every word there
admits a splitting with $k\ge2$, decrementing in any such splitting
leaves positive exponents. The same equivalence gives a well-defined
inverse. The following choices ensure
these conditions for every $t\ge s$.
\begin{itemize}
\item For $W=a$ neutral, absorb $\cnt R a,\cnt V a$ copies into
the lower left and right ends and $\cnt P a,\cnt Q a$ into the
upper ends. The projected ends now agree on each side. The
remaining exponents are $t-\cnt{RV}a>0$ and $t+e-\cnt{PQ}a$.
The projection of each intermediate word is determined by the
multiplicity of $a$ in it.
\item For $W=\fl{UD}$ and $d=N=1$, use \eqref{eq:frame}.
The remaining exponents are $n$ and $n+1$, with $n>0$.
The middle already accounts for the entire difference in the
counts of these letters. The projected ends are therefore equal
on each side, by their separate inclusions. Every intermediate
projection has even length and hence coincides with one of the
two endpoint projections.
\end{itemize}
A whole copy can be inserted or deleted without violating any
height condition. This finishes Theorem~\ref{thm:degrees}.

\section{Scope of the method}\label{sec:scope}

The use of a common period costs little in generality. If the
two powers have periods of the same positive rank, even one
occurrence sufficiently far out forces the periods to be cyclic
shifts of one another. Appendix~\ref{sec:two} gives an explicit
test length and reduces the comparison to a common primitive
period with legal ends.

\subsection{What requires a shelling?}

He \cite[\S4.1, Corollary~1]{HeS} counts chains with prescribed
rank increments for Dyck words by a scan. More generally,
qualitative eventual polynomiality here admits a logical explanation. In the common-period problem there are only $K$
omissions from the upper word in any lower occurrence. Encode
a chain on a fixed rank set by listing those positions and
the stages at which they enter. Use the successive leftmost
embeddings, now just at the chosen ranks, so that each chain
has exactly one code. Interior positions are specified by a
copy number and a bounded offset. The fixed ends, including
the extra $e$ copies, give finitely many other options.

For clarity, these codes can be tested in first-order logic on
the linear order of the $t$ copies. At each stage the next
retained letter after an omission is at distance at most $K+1$
if it exists. This tests greediness by Lemma~\ref{lem:greedy}.
At a position in the periodic part the full prefix height depends
only on the offset. Subtracting the contributions of earlier
omissions tests all prefix conditions. To check the bottom word,
the index of a retained letter is its original index minus the
number of earlier omissions. Within bounded distance of the
ends one tests the fixed words explicitly. Elsewhere its required
phase follows from its offset and that bounded number.
All distances just used are bounded in advance and are expressible
by order. Thus $f_S$ and, by subtraction, $h_S$ are integer
linear combinations of counts of first-order assignments on a
unary input. Eventual polynomiality follows, for example, from
\cite[Theorem~V.8]{CDL}. Once a polynomial is eventually
nonnegative, moving sufficiently far to the right also makes
all its finite differences nonnegative.

Even qualitative stabilization in the constant-size case follows
this way. To compare two encoded words, quantify at most $K$
additional deletions from the longer and compare retained letters.
Corresponding positions in the top have distance at most $K$,
so the test again uses bounded offsets. Use one tag for each
endpoint and the singleton rank codes for interior words.
For fixed size $N$ the
existence of $N$ distinct one-word codes exhausting the interval
and realizing a prescribed order is a first-order sentence.
Its truth on finite linear orders is eventually constant, and
there are only finitely many orders of size $N$. The argument
of Section~\ref{sec:iso} gives actual isomorphisms from the same
explicit $s$ used for strict growth.

Even the upper degree bound for $f_S$ can be proved directly.
Operate on the face lifts just described. Their two ends of a
longest gap are already aligned, so the column argument gives
\eqref{eq:cost}. The shelling identifies what survives inversion,
separately at every mark, and tracks these chains through insertion
and simultaneous changes of the height bounds.

It would be interesting to determine when the
top-degree seeds can have restriction ranks exactly $S$, and
to decide whether there is a CL-labelling for the interleaved
Dyck order. Our order answers the shellability question without
settling the latter problem.

\Needspace{8\baselineskip}
\section*{Verification and reproducibility}
\addcontentsline{toc}{section}{Verification and reproducibility}

The Lean~4.19.0 supplement \texttt{balanced-subwords.zip} is
independent of the proofs above. Its ten groups include the
common order and rank selection (\texttt{JGoal}), the tests for
admissibility, the shared-stack example, the comparison of
marked counts, the sharp bound, equality and minimum ranks,
and the insertion, degree and stabilization results. For
Theorem~\ref{thm:twolevels} the targets in \texttt{TrackReview}
distinguish a recursive atom ordering with prescribed first
chain from the construction of CL labels without a prescription.

For Theorem~\ref{thm:lift}, \texttt{HFGoal} proves surjectivity
on integral top cycles under $(\mathrm E_*)$ by elimination
on chains of words below a pivot and positions above it.
On these cycles \texttt{KGGoal} gives the equivalent reverse
filtration, with bases for the factors and their product.
\texttt{PFGoal} checks the combinatorial data for folds and
\texttt{PKGoal} covers insertion and the series for mixed
losses. More precisely, \texttt{PKGoal} states mixed positivity for each
occurrence and the series formula. The proof of
\texttt{Loss.whole\_row} treats the individual terms before
summing. The quotient-rank interpretation in
Theorem~\ref{thm:lossseries} uses the paper proof.
Chain-level identifications, naturality, simultaneous
splittings, CW models and homotopy arguments remain paper
proofs. The same applies to classical consequences, the
Segre identification, complexity and logical comparisons.
Some examples use only finite checks.

For Appendix~\ref{app:splice}, see the separate
\texttt{marked-cuts.zip}. The targets \texttt{Anchored.requested}
and \texttt{Splice.requested} cover the numerical flag inequalities
and both equality statements. The former uses integer coordinates
of cycles. The latter counts the two projections of actual word
chains and performs the shuffle inversion over the integers.

From the source root run \verb|python3 anc/extract.py| and unpack
the two resulting archives separately. In each directory see
\texttt{MAP.md} for the targets and \texttt{README.md} for the
Lean and Mathlib paths. Use \verb|python3 -IB reproduce.py --finite|
with Python 3.12 or later to check the records and finite examples
without running Lean. For a clean build with
kernel replay use \verb|--full| instead, adding \verb|--compare|
only for \texttt{balanced-subwords}. The archived replays of the
ten and two groups respectively start from \texttt{Init} at trust
level zero and allow only propositional extensionality, choice
and quotient soundness.

\Needspace{7\baselineskip}
\section*{Use of artificial intelligence}
\addcontentsline{toc}{section}{Use of artificial intelligence}
OpenAI's GPT-6.3-Astra in Codex was used extensively in the
research, including conjecture formation, counterexample searches,
proof construction and checking, formalization in Lean and
literature searches. It was also used to draft, translate and
revise the text. Separate model runs provided additional checks.
All parts of this work, including the supplements, have been checked and understood by a human.

\Needspace{6\baselineskip}

\clearpage
\section*{Supplementary proofs and applications}
\addcontentsline{toc}{section}{Supplementary proofs and applications}
Appendices A and B prove the boundary and projection results of
Section~\ref{sec:walls}. Appendix C tests the first atoms of the
common shelling. Appendices D and E complete the treatment of
periods. Appendix F compares the fixed occurrence with the union
over all copies. Appendix G applies the marked counts to
concatenation.

\appendix
\section{Nondecreasing boundaries}\label{app:wall}

We prove Proposition~\ref{prop:walls}.
\begin{proof}
Fix an embedding, and use $k$ for the number of missing pairs on
the axis in question. A missing neutral can always be inserted.
If $k>0$, take any missing rise and the last missing fall.
Consider a cut seeing that fall. Let $x,y$ be the lower prefix
counts and let $\eta$ be $1$ if the cut sees the chosen rise
and $0$ otherwise. At most $k-1+\eta$ missing rises have appeared.
By the upper constraint and \eqref{eq:slope},
\[
            y+k\le b(x+k-1+\eta)\le b(x+\eta)+k-1.
\]
This suffices for the insertion. Earlier cuts use monotonicity.
This proves (R).

For the relaxation assertion take a subword of the retained top
in the same fibre, satisfying $y\le b(0)+x$ at every cut.
Suppose some prefix has $y>b(x)$. There has already been a
plateau before $x$, since otherwise $b(x)=b(0)+x$.
Apply \eqref{eq:plateau} at the first plateau, whose height is
at most $b(x)$. The entire top has at most $b(x)+1$
falls of this type. The prefix therefore uses all these falls.
Equality of final balances forces the subword to retain every
rise of that type too. Its projection on this axis agrees with
the top, a contradiction. The converse follows from
\eqref{eq:slope}. The relaxed constraint is a constant lower
bound on height. The cut argument at the end of
Theorem~\ref{thm:common} works verbatim at this height. An extreme
addition still lies below the given top, proving $(\mathrm E_0)$.

For necessity use one axis, writing $P=U^xD^a$, $a=b(x)$.
If $b(x+1)\ge a+2$ take the three words
\[
                     P,\qquad PUD,\qquad PUDDU .
\]
The direct embedding is a prefix. Adding the final two letters to
$P$ uses the last missing fall but violates \eqref{eq:wall} at $PD$.

Now assume \eqref{eq:slope}. From a plateau violating
\eqref{eq:plateau} take the last flat step before the first
subsequent rise. Thus we may choose $x$ and $k\ge1$ with
\[
 b(x)=b(x+1)=a,\qquad b(x+2)=a+1,\qquad b(x+2+k)\ge a+2 .
\]
Put $K'=U^k$. The words
\[
         PHK',\qquad PUHK'D,\qquad PUUDHK'D
\]
lie in one fibre and satisfy \eqref{eq:wall}. The direct
leftmost occurrence leaves $UUD$ before $H$ and the final
$D$ unmarked. Taking the first of those rises and the first
unmarked fall gives $PUDHK'$, illegal at $PUD$. The neutral
separator is used in this direction.
\end{proof}

\section{A prescribed first chain}\label{app:prescribed}

The extra conclusion is about words. For instance
$[\fl{UKD},\fl{UHUKDKD}]$ with two neutrals $H,K$ has level sizes
$1,6,7,1$. The atoms $\fl{HUKD},\fl{UHKD}$ have distinct common
covers $\fl{UHUDKD},\fl{UHUKDD}$. Thus even this example is
not a lattice. Each fixed type of atom will be encoded by a
shuffle of two fixed words. The inversion order on shuffles with
fixed support is classical \cite[Proposition~3.8]{Bubble}.
Only some shuffles may occur. For example, with single-letter
types, between $\fl b$ and $\fl{bttb}$ the two atoms adding the
$t$-projection are $\fl{btt},\fl{ttb}$, with $\fl{tbt}$ missing.

The proof uses two scans.
For the type of the prescribed first atom we require the outside
letters to have at least as many letters of this type to their
left as in that atom. We scan from the left subject to these
bounds, then from the right to order the remaining atoms of this
type. The ordinary score counts pairs consisting of a letter
of this type followed somewhere by an outside letter.

For a reason to reverse the scan, give $\fl a,\fl b,\fl c$ distinct
types and take $[\fl{abc},\fl{abcabc}]$. In increasing ordinary
score the $\fl a$-atoms are $\fl{abca},\fl{abac},\fl{aabc}$,
with scores $2,3,4$. Suppose we want $\fl{aabc}$ first.
Moving it to the front of this list would leave $\fl{abca}$
second. But their respective sets of upper covers are
\[
 \{\fl{ababc},\fl{acabc}\},\qquad
 \{\fl{abcab},\fl{abcac}\}.
\]
They are disjoint, so exchange would fail at the second atom.
The two scans put $\fl{abac}$ second. It shares the upper
cover $\fl{ababc}$ with $\fl{aabc}$.

We prove Theorem~\ref{thm:twolevels}. Fix $\mathcal T(A,B)$ with the
type projections of Section~\ref{sec:twolevels}.
\begin{proof}
Every subinterval has the same description with its own endpoints.
For $X\sub W$ in it, fix an occurrence of $X$ in $W$ and adjoin
all positions of any selected types in $W$. This proves the rank
claim. In particular an atom above $X$ of type $i$ adds the whole
missing part of that projection. In any such atom, every occurrence
of $X$ uses all letters outside $i$. Every occurrence of the atom
in $W$ uses all the $i$-letters of $W$.

Recall the recursive atom ordering test
\cite[Definition~5.10 and Theorem~5.11]{BWI}. At each visit to $X$
order the atoms above it. After a step $P\lessdot X$, put first the
\emph{old} atoms, those above a sibling of $X$ earlier at $P$.
If an atom $Y$ and an earlier one lie below $W$, a cover of $Y$
below $W$ must lie above some earlier atom. We verify this exchange
and the inheritance of the old initial segment separately.

\smallskip\noindent\emph{A shift and its witness.}
For an $i$-atom $Y$ let $s_i(Y)$ count pairs of positions with
the first of type $i$ and the second outside $i$. Consider
\[
      Y=R C b S,\qquad Y'=R b C S,\qquad X\sub R b S,
\]
where $C$ is a nonempty block of type $i$, the type $u$ of $b$
is different and $\pi_u X\ne\pi_u B$. When $Y'\sub B$ this gives
another $i$-atom, with score smaller by $|C|$.

Suppose all such shifts at $X$ put $Y'$ earlier. Below a fixed
$W$, the earliest $i$-atom is then obtained from the leftmost
occurrence of $X$ in $W$ by filling type $i$. To see this, take the
leftmost occurrence $J$ of $Y$ in $W$ and the leftmost occurrence
$I$ of $X$ in $J$. If $I$ is leftmost in $W$, we are done, since
$J$ is $I$ together with all $i$-positions. Otherwise a letter at
a position $p$ skipped by $I$ equals the letter $b$ at its next
used position $q$. Position $p$ is outside $J$, by greediness
inside $J$. Thus $u\ne i$ and type $u$ still changes. There is
at least one position of $J$ strictly between $p$ and $q$, by
greediness of $J$. These positions form a block $C$ in $Y$ as
above. Replacing $q$ by $p$ gives $Y'$. Filling all $u$-positions
of $W$ into $J$ gives the required common cover of $Y,Y'$ below
$W$. Iteration proves the assertion about the earliest atom.
Compare the single-position exchange for representative embeddings
in \cite[proof of Proposition~61]{Smith} and the exchange on
positions in \cite[Appendix~A.3]{HeS}. Here the interleaving changes even
though all type projections stay fixed. The witness must cover
both resulting words in the word order.

In particular an atom other than this first one of its type
already has an exchange witness. For a first one with an earlier
atom of another type, take the first atoms of both types below
$W$. They use the same leftmost occurrence of $X$. Filling both
types gives a common cover.

\smallskip\noindent\emph{Keeping old atoms first.}
At each visit put old atoms before new ones and within each part
order by increasing score, breaking ties arbitrarily. There are
no old atoms at the root. We show inductively that the shifts
above always lead to earlier atoms. It suffices to check that
old atoms stay old. Suppose $P\lessdot X$ added type $f$. In a
shift above $X$, $f,i,u$ are distinct. If $Y$ is old, there is
an earlier sibling of $X$ below $Y$, of type $g=f$ or $i$.
By the induction hypothesis we may take the first such $g$-atom
of $P$ below $Y$.

The leftmost occurrence of $P$ in $Y$ avoids $C$. Indeed all
$u$-positions are forced, so every occurrence matches the same
index of $P$ at the displayed $b$. Some occurrence through $X$
avoids $C$. The part before $b$ of the leftmost one is no later,
so it fits in $R$. For $g=f$ filling $g$ still avoids $C$.
For $g=i$ the filled word contains the displayed block immediately
before $b$. Shift it at $P$. The result lies below $Y'$ and is
even earlier at $P$. Both cases give oldness at $X$. This proof
also works in a subtree starting with any required initial set
closed under the shifts. Indeed, sorting by score separately
inside and outside that set makes every shift an improvement
at the first visit. Reversing every word gives the mirror version.

\smallskip\noindent\emph{Prescribing the first atom.}
At the initial vertex $P$ let the desired atom $F$ have type $f$.
Group the atoms by type with $f$ first. In $F$ record for each
outside letter, in order, the number of $f$-letters before it.
Use these numbers as lower bounds for the corresponding outside
letters of an $f$-atom. First take those meeting all bounds in
order of increasing $s_f$, then the rest in order of increasing
score on reversed words. The first atom is $F$. Indeed the
two subwords are fixed, the recorded numbers determine the
interleaving, and their sum is the score. Use increasing ordinary
scores in the other groups.

Below any $W$, among $f$-atoms meeting the bounds, take the
leftmost occurrence of $P$ subject to the bounds and fill $f$.
In the scan of $W$ an outside letter can be used as soon as its
required number of $f$-letters has passed. This greedy scan
succeeds whenever a feasible occurrence exists, by induction on
the matched indices. The shift proof above applies verbatim
with one proviso. Choose $p$ eligible for the index at $q$.
Such a $p$ exists at the first discrepancy from the constrained
scan. The shift preserves every bound since only that outside
letter changes its count. This gives the first feasible atom
and an exchange for every other feasible one.

For the second group consider the mirror scan without bounds.
Its final atom depends only on $P,W,f$. Starting from a feasible
atom, every mirror shift preserves feasibility, since moving an
outside letter to the right cannot decrease its count. Thus the
final atom is feasible if any feasible atom exists. Starting
instead from the second group, each shift improves the mirror
score until one reaches that final atom or enters the first
group. Entry into the first group is itself an improvement.
Thus the mirror scan ends in the first group if that group
is represented under $W$. Otherwise its endpoint minimizes
the mirror score in the second group under $W$. In either
case an atom $X$ in the second group with an earlier witness
admits an improving shift.
In a later type, ordinary shifts apply, and a witness from an
earlier type can use the ordinary leftmost occurrence, since
the entire earlier type precedes the current one.

Finally consider the initial set inherited just after $P\lessdot X$.
If $X$ is in the first group, all earlier witnesses are feasible
$f$-atoms. For an old $Y=RCbS$ take the first feasible witness
under $Y$. The constrained scan of $P$ in $RbS$ succeeds via $X$.
Inserting $C$ just before the forced $b$ leaves the scan unchanged.
It is already waiting for $b$ there, and $C$ contains neither $b$
nor any $f$-letter. Thus the witness lies below $RbCS$. For $X$
in the second group use the mirror proof. The mirror-first
$f$-atom under $Y$ is earlier than $X$ by the preceding paragraph,
and avoids the mirrored block by the forced-letter argument.
For $X$ of a later type the ordinary proof works within its type.
If the earlier witness is of the type just added above $X$,
that entire type precedes $X$, and the shifted word contains an
atom of this type above $P$. In each case the initial set is
closed in the required direction, so the subtree construction
applies.

The first atom inherits an empty initial set. In its subtree we
can start afresh with the next prescribed step. Repeating this
along the chosen chain gives the result. For a one-element
interval we use the empty atom order.
\end{proof}

\section{First atoms and the prefix of a chain}\label{sec:roots}

\front{Numbering}
The references to Proposition~3.10 and Example~3.11 in
\cite[\S1.3]{Labels} correspond here to Proposition~\ref{prop:first}
and Example~\ref{rem:CL}. They concern the prescribed choices in
one shelling. Theorems~1.2 and~1.3 of that paper test the existence
of labellings independently of these choices.

Here is a consequence of the order in which we test a ridge.
For a finite bounded graded poset we call a restriction map
\emph{determined by prefixes} if membership of $x_i$ in
$\res(C)$ depends only on $x_0,\ldots,x_{i+1}$.
Include the endpoints in lists of chains. A root $q$ at $x$ is
a saturated chain from the bottom to $x$.

\begin{proposition}\label{prop:first}
A linear order $\Gamma$ of maximal chains is a shelling with
restrictions determined by prefixes if and only if it extends
the elementary comparisons of a recursive first atom set.
The first atoms are then unique for this order. This property
passes to rank selection in order of first appearance.
It holds for the common shelling, with the same choices on
every surviving rooted interval.
\end{proposition}

We use Lacina and Stadnyk's definitions
\cite[Definitions~5.1 and~5.9]{LS}. Write $\Omega(q,x,y)$ for
the chosen atom of $[x,y]$ when $x<y$. The elementary comparison
puts the chosen middle of a rooted two-step segment before any
other middle with the rest of the chain unchanged.
For $x\lessdot a<y$ set
\[
 b(a)=\Omega(qa,a,y),\qquad T(a)=\Omega(q,x,b(a)).
\]
The axioms say that the fixed points of $T$ are precisely the
chosen atom, and that iterating $T$ from each other atom reaches
this fixed point. Indeed the reverse list of iterates, omitting
the starting atom, is the list in Definition~5.1(ii), with
$b_i=b(a_{i+1})$. In (ii)(c) the root must end at $a_{i+1}$ as
in Figure~7 and in \cite{DM}. A cover requires only its forced
choice.

\begin{proof}
Fix $q$ and any saturated suffix from $y$ to the top. By
\eqref{eq:partition}, valid for every pure shelling, there is a
unique completion with no restriction vertex in $(x,y)$.
The prefix condition makes this test independent of the suffix.
Choose the first step of this completion. On two steps this
gives exactly the elementary comparison.

Let $C_a$ be the first completion also required to pass through
$a$. Its next vertex is $b(a)$. The only possible restriction
vertex in $(x,y)$ is $a$, which is in the restriction exactly
when $T(a)\ne a$. Thus $T(a)=a$ exactly for the chosen atom.
Otherwise replacing $a$ by $T(a)$ in $C_a$ gives an earlier chain,
so $C_{T(a)}<_\Gamma C_a$. This proves the iteration axiom.

Conversely, for given first atoms there is a unique segment
between $x,y$ following the chosen middle at every consecutive
triple. Induct on length. After the first step to $a$ the unique
such tail starts with $b(a)$, so the initial triple works precisely
when $T(a)=a$. Fill the gaps of a face upwards by these segments,
extending the root as we go. Every other completion admits an
earlier replacement outside the face. Applying this to the
intersection of two facets proves shellability, and applying it
to a ridge identifies the restriction with the unchosen middles.
This proves the converse and uniqueness. For this direction,
compare \cite[Theorem~5.13 and Remark~5.14]{LS}. With a linear
extension given, the shelling and restriction formula are also
proved in \cite[\texttt{Rfas.lean}]{DM}. Here we start in the
other direction with a shelling and recover the choices from its
prefixes. The prescribed total order makes every repair terminate.

On selecting ranks, the restriction of each first appearance
is unchanged as in Corollary~\ref{cor:compatible}. To recover
its full prefix through the next retained vertex, it suffices
to fill the gaps through that vertex. Thus the prefix condition
persists, also for successive selections.
Finally, in Corollary~\ref{cor:test} identify any two occurrences
of $X_{i+2}$ by the unique increasing bijection. Given the same
word prefix, this identifies all earlier lifts and all data
for the three trials, including activity at earlier ranks.
Theorem~\ref{thm:common} preserves these first completions.
\end{proof}

The order $\Gamma$ matters. The public examples in \cite{DM}
include a nine-element recursive first atom set with a cycle
of replacements and a nonshellable example on $33$ elements.
We do not infer termination from the two axioms alone.
The prefix test also gives a CR-labelling
\cite[Definition~5.2]{BWI}. Give the first edge label zero.
At each internal vertex subtract one from the preceding label
if the vertex is in the restriction face, and add one otherwise. This is a
chain-edge labelling, with the unique rising segment just proved.

\begin{example}[A limit of the rule]\label{rem:CL}
The same restrictions need not arise even from a topological
chain-lexicographic labelling. We use the interval drawn by
Cervetti \cite[p.~62, Figure~3.1]{Cervetti} and test the
particular restrictions of our shelling. In $[\fl{UD},(\fl{UD})^5]$ write
\[
\begin{gathered}
 x=\fl{UD},\quad a=\fl{UDUD},\quad b=\fl{UUDD},\\
 z=\fl{UDUDUD},\quad w=\fl{UUDUDD},\quad
 u=\fl{UDUDUUDD},\quad v=\fl{UUDUDUDD}.
\end{gathered}
\]
Apply Lemma~\ref{lem:best} to each two-step segment. Positions
are taken in the given upper word. The added positions need
only read the chosen middle.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Root & Upper word & Leftmost last root word & Added & Middle\\
\midrule
$x$   & $z$ & $1,2$     & $3,6$ & $a$\\
$x$   & $w$ & $1,3$     & $2,6$ & $b$\\
$x,b$ & $u$ & $1,3,4,7$ & $2,5$ & $z$\\
$x,a$ & $v$ & $1,3,4,5$ & $2,8$ & $w$\\
\bottomrule
\end{tabular}
\end{center}
In row three position $2$ is active at $\{1,4\}$, whereas in
row four no pending position is active at $\{1,3\}$.
The first two rows force equality of the first labels, since
the two rooted segments prefer opposite first edges. Thus
strict lexicographic preference on pairs forces the second labels
to satisfy
\[
 \lambda(a,z)<\lambda(b,z)\le\lambda(b,w)
             <\lambda(a,w)\le\lambda(a,z).
\]
Equivalently the elementary comparisons force
\[
 (a,z,u)<(b,z,u)<(b,w,u),\qquad
 (b,w,v)<(a,w,v)<(a,z,v).
\]
Whichever triple begins earlier, the start of the other separates
two chains sharing the same first two steps. This violates (LC)
in \cite[Definition~6.1]{LS}. See also their Example~6.7.

The interval itself has an EL-labelling. Assign $1,7$ going to
$a,b$, then $2,8$ going to $z,\fl{UUUDDD}$ and $6$ to the rest,
then $3$ going to $v$ and $5$ to the rest, finally $4$ from $v$
and $0$ otherwise. The second level consists of all five Dyck
words of semilength three. All lie above $b$, all except
$\fl{UUUDDD}$ above $a$, and all below $v$. Every third-level
word lies above $z$ (delete a rise and a fall from the top).
Thus each internal level in a subinterval forces respectively
$a,z,v$ for a rise, with $b$ forced instead of $a$ for upper
endpoint $\fl{UUUDDD}$. These choices are feasible and have
strictly least available labels.
\end{example}

For the distinction between partially and totally ordered
labels, and examples separating recursive atom orderings
from edge labellings in these word orders, see
\cite[Theorems~1.2 and 1.3]{Labels}.

\section{Degree exceptions for periods of rank one}\label{app:unit}

We prove Proposition~\ref{prop:unit}. We keep the notation of
Sections~\ref{sec:degree} and~\ref{sec:unit}.

\subsection{An upper bound using the chosen coordinate}

For $W$ a neutral letter, a seed has at most one good cut.
Indeed, after the first of two good cuts the next column would
have a skipped position followed by a permanent letter, all within
a constant run. At the step when this position is added, it is
active, contrary to Lemma~\ref{lem:greedy}. This gives degree zero.

For $W=\fl{UD}$ write $q_i$ for the increase in the number of
$\fl U$'s from $E_0$ to $E_i$. Thus $q_r=N$, $d\le N\le r$.
If $(a,a')$ contains no restriction rank, the proof of
\eqref{eq:cost} uses only steps of this type and gives
\begin{equation}\label{eq:axis}
                 b-1\le2q_a+2(N-q_{a'}).
\end{equation}
For a single selected rank $i$, using $(0,i)$ and $(i,r)$
bounds $b-1$ by $2\min(q_i,N-q_i)$. If $N=d$ is odd, this is
at most $d-1$. If $N=d=1$, use the single step increasing this
coordinate as the stretch in \eqref{eq:axis}. We get $b\le1$
for every rank set.

\subsection{Two rows and three gaps}

Keep $W=\fl{UD}$. Write $c$ for the proposed degree, including
the reduction by one in Proposition~\ref{prop:unit}. The only
possible odd value of $c(S)$ is $d$, so the preceding upper
bounds apply in all required cases. As before we can assume $c>0$.
First assume $c\ge2$ and that either $c$ is even or $|S|\ge2$. Put $h=\lfloor c/2\rfloor$.
Choose $a<b$ in $\{0,r\}\cup S$ so that there are integers satisfying
\begin{equation}\label{eq:quota}
   x+y+z=c,\qquad 0\le (x,y,z)\le(a,b-a,r-b),\qquad
   \max(x,y,z)\le h ,
\end{equation}
with componentwise inequalities.

To see that this is possible, call $i\in S$ central if
$i,r-i\ge c/2$. For even $c$ and central $i$ use $a=0,b=i$
and $(x,y,z)=(0,h,h)$. For odd $c$ and central $i$ use $i$
and any other selected rank in increasing order. If no $i$ is
central take the last $a<c/2$ and the first $b>r-c/2$ in
$\{0,r\}\cup S$. Then $a+r-b\ge r-g\ge c/2$, so both are
internal. In the latter two cases the three gaps are positive,
their sum is $r\ge c$, and the sum of any two is at least
$\lceil c/2\rceil$. Truncating each at $h$ leaves total at
least $c$. Indeed, if only one is shortened the total is at least
$h+\lceil c/2\rceil=c$. If two or more are shortened the total
is at least $2h+1$.
This gives \eqref{eq:quota}.

Use two rows of fragments, with each group in the table repeated
the specified number of times. Commas separate successive marks.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Increments in the three gaps & Lower row & Upper row & Repetitions\\
\midrule
$(1,1,0)$ & $\up,\dn$ & $W,W$ & $h-z$\\
$(1,0,1)$ & $\up,\dn$ & $\up,\dn$ & $h-y$\\
$(0,1,1)$ & $\eps,\eps$ & $\up,\dn$ & $h-x$\\
$(1,1,1)$ & $\eps,\up,\dn$ & $\up,W,\dn$ & $c-2h$\\
\bottomrule
\end{tabular}
\end{center}
There are $c$ marks, each visible in at least one row. The
fragments are nested and concatenate in each row to a legal
word. The last group contributes $\fl{UD}$ and $\fl{UUDD}$.
The ranks of the two rows are $x,x+y$. Use the frames of
Section~\ref{sec:marks} after $a-x$ and $b-x-y$ additions.
Indeed $0\le a-x\le b-x-y\le r-c$ by $x\le a$, $y\le b-a$
and $z\le r-b$. The resulting words have relative ranks $a,b$. A row at rank
zero is fixed, so Lemma~\ref{lem:read} still distinguishes the
chains on $S$.

\subsection{An odd mark supplied by the frame}

It remains to treat $c=1$, or $c$ odd with just one selected
rank. In these cases $c=d=2j+1$ and $N>d$. Indeed the degree
would have dropped if $N=d$. There is a selected rank $i$ with
$i,r-i\ge j+1$, since this is automatic for $c=1$ and otherwise
follows from the gap bound. Put $u=i-j-1$, so $0\le u<r-d$.

In the frame of Section~\ref{sec:marks} take $c=d$. Among its
$r-d$ additions there are $N-d>0$ pairs of this type. We can
leave one of them until after $u$ steps by moving the last such
step to the end. Additions of other types commute with it in
a fixed occurrence, as each projection sees one original stage
or the other. At stage $u$ take a legal addition of a missing
rise and a missing fall of this type, for example the first
missing rise and last missing fall.

We designate one new letter as a fragment at the cut and
keep the other in a fixed end, possibly adjacent to it. If the rise
lies to the left of the cut, keep it and place the fall at the
cut. The two new letters now contribute a nonnegative
amount to every prefix. Otherwise keep
the fall and bring the rise forward to the cut. Prefix heights
in that coordinate cannot decrease and the projections to
other coordinates are unchanged. This leaves a legal word $L'\lambda R'$
with $\lambda$ a single letter at the cut. The two ends still
lie between the respective lower and upper ends. Their
concatenation alone need not be balanced.

Insert $W^j$ just before $\lambda$. The $d$ individual letters
of $W^j\lambda$ can now serve as fragments at $d$ marks among
the $n$ periods. Interspersing whole periods preserves legality.
Each fragment fits in an extra copy of $W$ and the resulting
rank increase is $u+1+j=i$. Only the injectivity in
Lemma~\ref{lem:read} is needed here. Cancelling the two fixed
ends there does not require them to form a legal word.

For $r=1$ the closed size is two, and either $d=0$ or $N=d=1$.
For $r\ge2$ maximize the one-rank degrees, including zero for the
endpoints. If $d<r$, a middle rank gives $c(S)=d$ for a singleton
$S$. If $d=r$, it gives $2\lfloor d/2\rfloor$ and $N=d$. This
proves the size formula.

\section{Two different periods}\label{sec:two}

Suppose now that the two periods can differ. Write
\[
             A_t=PF^tQ,\qquad B_t=RG^tV,
\]
where $F,G,PQ,RV\in\cD$, $\rk(F)=\rk(G)>0$ and
$\rk(RV)-\rk(PQ)=r>0$. Put $C=|RV|$ and
$s=1+C+\max(0,C-|PQ|)$. The necessity of conjugate periods
for bounded deletion distance along infinitely many exponents
is known. See the necessity direction of \cite[Proposition~6]{MS}
and the block comparison in \cite[\S2.2]{HePower}. We give the
short argument with a threshold for one occurrence, because the
cut also determines suitable legal ends.

\begin{proposition}\label{prop:two}
If $A_t\sub B_t$ for even one $t\ge s$, then
$F=XY$, $G=YX$ for some $X,Y\in\cD$. Writing $G=Z^p$ with
$Z$ primitive, $p\ge1$, we have for all $t\ge1$
\begin{equation}\label{eq:two}
          A_t=(PX)Z^{p(t-1)}(YQ),\qquad
          B_t=RZ^{p(t-1)+p}V .
\end{equation}
\end{proposition}
\begin{proof}
If any rise or neutral letter occurred more often in $F$ than
in $G$, then $t>C$ would preclude containment. Equal rank now
forces equality separately for each such letter, and balance
does so for the falls. In particular the two lengths agree.
In an embedding, at most $C$ lower copies of $F$ use letters
outside $G^t$. Of the others, at most $C-|PQ|$ have a skipped
position between their first and last letters. Thus one full
copy occurs consecutively inside $G^t$. It is a rotation, as
claimed. The two pieces $X,Y$ are prefixes of legal words and
their net vectors sum to zero, so both are legal. A shortest
root $Z$ is legal for the same reason, since its net vector
times $p$ vanishes. Expanding $(XY)^t$ gives \eqref{eq:two}.
\end{proof}

The threshold \eqref{eq:threshold} for the rewritten family
is $s$ in the new variable $p(t-1)$. Thus from $s+1$ in the
original variable we have eventual incomparability, or the
degree and isomorphism conclusions from the primitive family.
For a shift $t=t_0+x$ with $p(t_0-1)\ge s$, put
$a=p(t_0-1)-s$. Positivity of the expansion is preserved, since
\[
 \binom{a+px}{k}=[z^k](1+z)^a
           \sum_{j=0}^{k}\binom{x}{j}\big((1+z)^p-1\big)^j .
\]
The diagonal multiplier is $p^k$. Conjugacy alone does not imply
containment. With three distinct neutral letters,
$(ab)^t\not\sub(ba)^tc$ for $t>0$.

\section{What the union of embeddings records}\label{sec:ramsey}

\front{Comparison with fibre formulas}
Quillen's filtration \cite[Theorem~9.1]{Quillen} and the homology
decomposition of Björner, Wachs and Welker \cite[Theorem~4.1]{BWW}
use fibres over principal ideals and upper links. Here a single
position interval need not even map onto the lower mark ideal.
For neutral letters in $[a,aba]$, take $E=\{3\}$ and $S=\{1\}$.
The face $ab$ belongs to this ideal but has no lift containing $E$.
Even surjectivity on faces does not suffice for the simplicial
criterion \cite[Corollary~4.4, author version]{BWW}. For
$[\eps,aba]$ with both interior ranks, the inverse image of the
simplex on $a<ab$ consists of the edge $\{1\}\subset\{1,2\}$
and the isolated vertex $\{3\}$. The inverse image of its boundary
has dimension zero, yet the former inverse image is disconnected.

There \emph{is} a direct fibre argument for the union. Assume
$(\mathrm E_*)$ and $S\ne\varnothing$. On the selected ranks read
$\cA(A,B)^{\mathrm{op}}$ into $(A,B)^{\mathrm{op}}$.
Over a principal ideal at $y$ one obtains the selected
$\cA^*(y,B)$, and over its strict part $\cA(y,B)$, both with
orders reversed. If $u$ selected ranks lie above $y$, these have
dimensions $u$ and $u-1$ respectively. By
Proposition~\ref{prop:raounion} the former is $(u-1)$-connected.
Thus \cite[Theorem~1.1]{BWW} gives the word complex with the joins
of the weak fibres and the corresponding lower word intervals
wedged on at their vertices $y$. Keep the attachment points when
the base is disconnected. The functorial version in \cite[Theorem~4]{AR}
concerns commuting squares with connected base posets, an injective
map between them and the required connectivity of the fibres of
both vertical maps. This comparison
starts from the union. In Theorem~\ref{thm:pinch} both the
relative target and the intermediate identifications depend on
the prescribed $E$.

After summing over $E$, the matrix calculation recovers Smith's
formula \cite[Theorem~36, (3)]{Smith} on the retained ranks.
Indeed, undo the signs in \eqref{eq:loss} and fix a proper word
$x$ in $[A,B)$ at a retained rank. For $B[X]=x$ the sum
$\sum_E G^{-1}(E,X)$ is the retained word Möbius number from
$A$ to $x$, by uniqueness of the chain lift. Write $m_x(Y)$
for the number of occurrences of $x$ in $B[Y]$. Summing
$(Z-G)(X,Y)$ over the copies of $x$ gives
$m_x(Y)-\ind_{m_x(Y)>0}$. Since every such $X$ is proper,
\[
 \sum_Y m_x(Y)\nu(Y,T)
 =\sum_{X:\,B[X]=x}\ \sum_{X\subseteq Y\subseteq T}\nu(Y,T)=0
\]
by Möbius inversion on the retained position sets.
Thus the factor multiplying the word Möbius number in
$G^{-1}= \nu+G^{-1}(Z-G)\nu$ is
\[
         -\sum_{Y:\,m_x(Y)>0}\nu(Y,T).
\]
This is the Möbius number of the proper position sets containing
some copy of $x$, with a bottom and top adjoined.

In the Dyck and Schröder cases the last poset before adjoining
bounds is He's weak occurrence union
\cite[Lemma~3]{HeD}, \cite[Appendix~A.3, (8)]{HeS}. Its reduced rational
homology vanishes below the top degree. The same holds in links,
using a weak union inside the first position set and ordinary
fixed-position intervals above it. Hence the vanishing persists
under rank selection. Already this yields the rational
homology decomposition on the union by the fibre test just given
and \cite[Theorem~4.1]{BWW}.

Number the retained ranks starting with $0$ at $A$. For $x$ at
step $j$ the weak union has levels $j,\ldots,|S|$, hence
dimension $|S|-j$. The signs of the word and union factors are
$(-1)^j$ and $(-1)^{|S|-j}$, allowing zero. Their product has
the opposite sign to $(-1)^{|S|+1}$ for the position term.
Thus Smith's correction subtracts from the signed position count. One can also see
surjectivity on total rational top homology in He's argument.
For nonempty $S$, put $d=|S|-1$ and adjoin the position intervals in order of
their bottom copies. Each overlap is the selected hit complex
at the new copy, as in Proposition~\ref{prop:raounion}, so has
zero reduced homology below $d$. Now adjoin the words from
bottom to top in the mapping cylinder. At the $j$th selected
rank the attaching link is the join of a lower word interval
and a weak union, both selected. These are rationally
Cohen--Macaulay of dimensions $j-2$ and $|S|-j$, respectively.
Mayer--Vietoris gives surjectivity on $\widetilde H_d$ throughout, and
the retraction reads positions. For empty $S$ use augmentation.

Although He's statements use rational coefficients, this last
argument for the total map also works over $\ZZ$. Indeed the
completion and overlap covers are combinatorial, so the same
induction by augmented Mayer--Vietoris applies over $\ZZ$.
Below the first selected set in an overlap, the replacement
test is the same inside that set, with positions reindexed.
The remaining link factors are fixed-position intervals.
This gives the link vanishings needed for rank selection as
well. In the joins there is no torsion term, since only top
homology remains in the factors and that group is free.
The difference in \eqref{eq:loss} and the kernel in
Theorem~\ref{thm:lift} refer to a \emph{prescribed} occurrence.

\front{A single order on all embeddings}

Proposition~\ref{prop:raounion} allows the order above an element
to depend on the root. We give an obstruction to obtaining all the
orders by restriction of a single linear order as in
\cite[Definition~53 and Theorem~57(a)]{Smith}.

\begin{proposition}\label{prop:ramsey}
In the Dyck pattern poset take $A=UD$ and $B=U^{n+1}D^{n+1}$.
For all sufficiently large $n$, no linear order of the elements
of $\cA(A,B)$ induces a recursive atom ordering after bounds are
adjoined. This holds already for $n\ge R_{360}(6)$, the ordinary
multicolour graph Ramsey number.
\end{proposition}
\begin{proof}
A linear order would have to pass the following test. For
$p\lessdot M\lessdot Y$ call $Y$ old at $p$ if some element of
$(p,Y)$ precedes $M$. Among the covers of $M$, the old ones
must come first for each $p$ separately.

In any edge ordering of $K_6$ some edge is first in one triangle
and second in another. Otherwise colour the edges coming first
somewhere red and the rest blue. Every triangle has a red first
and a blue second edge, contradicting $R_2(3)=6$.

Index the rises and the falls separately from $0$ to $n$ and
retain both positions numbered $0$. Let $[I,J]$ retain in addition
the positive rise indices $I$ and fall indices $J$, with
$|I|=|J|$. We use sizes one, two and three. All these sets belong
to the strict poset. Covers add one index of each kind, and no
intermediate set between two of our sets can omit the two anchors.

Fix six positive rise indices. For each pair $J$ of positive fall
indices, order the edges $I$ on the six rises by the proposed
order of $[I,J]$. Choose an edge $I$ first upon adjoining $a$
and second upon adjoining $b$. In the latter triangle replacing
$i_*\in I$ by $b$ gives the earlier edge. Use $(I,a,b,i_*)$ to
colour $J$, with at most $15\cdot4\cdot3\cdot2$ colours. Take
six fall indices with a common colour on their pairs
\cite[Theorem~B]{Ramsey}. For the common $I$, order the edges
of this second six-set by $[I,J]$. Choose $J$ first upon adjoining
$c$ and second upon adjoining $e$, with replacement of $j_*$
by $e$ giving the earlier edge. Put
\[
 M=[I,J],\qquad Y=[I\cup\{b\},J\cup\{c\}],\qquad
 Z=[I\cup\{a\},J\cup\{e\}].
\]
For $p=[I\setminus\{i\},J\setminus\{j\}]$ the alternatives
to $M$ below $Y$ replace $i$, $j$, or both.
Replacing $j$ gives a later set, and replacing $i$ gives an
earlier set exactly for $i=i_*$. If both single replacements
are later, so is the double one. Replace the fall \emph{first},
then use the common colour for the rise comparison at the new
fall pair. Thus $Y$ is old exactly for $i=i_*$. Below $Z$ the
same order of replacements shows that $Z$ is old exactly for
$j=j_*$. Taking just one equality at a time forces opposite
orders of $Y$ and $Z$.
\end{proof}

The word interval here is a chain. The obstruction is to the
specified sufficient hypothesis for transfer. It does not even
preclude a separate order on the covers of each element.

\section{Concatenation at a marked letter}\label{app:splice}

This application of Proposition~\ref{prop:mark} concerns $\cD$.
For $[A,B]$ of rank difference $r>0$ and an occurrence $E$ of
$A$ in $B$, write $h^{A,B}_S(E)$ for its marked flag number.
We use a comparison in which letter names may change.

\begin{lemma}\label{lem:names}
Let $\phi$ send each paired type to a paired type, preserving
rise and fall, and each neutral letter to a neutral letter.
Write $E=\{e_1<\cdots<e_l\}$ and put $e_0=0$.
Suppose $\phi$ is injective on the set of letters used in
each $(e_{i-1},e_i]$ separately, and on the letters in the
suffix $(e_l,|B|]$. For every $S\subseteq[r-1]$,
\[
       h^{A,B}_S(E)\le h^{\phi A,\phi B}_S(E).
\]
There is equality if the map on paired types is injective.
\end{lemma}
\begin{proof}
The map preserves rank and subword comparisons. Each new height
is a sum of old heights. In any face the successive leftmost
matches after mapping are weakly to the left of the original
matches, by induction from the top. Thus the two ideals defining
the relative chains at $E$ in Section~\ref{sec:cap} map to their
counterparts.

For a face marked $E$, every mask in the lift contains $E$.
If a skipped letter at $p$ could now match the next retained
letter at $q$, then $p\notin E$ and there is no mark strictly
between them. They lie in the same piece of the hypothesis,
so they already agreed, contrary to Lemma~\ref{lem:greedy}.
Hence the masks do not change. Reading the original top on them
recovers the face. The induced map on relative chains is therefore
injective in the basis of faces at $E$. For the least mark use
augmented chains. At the top dimension $|S|-1$ there are no
incoming boundaries, so the inequality follows. This includes
the empty rank set, when only the direct leftmost mark contributes.

If paired types stay distinct, the greedy masks of any target
face marked $E$ read legal words in the original alphabet.
They are still greedy there, since equal letters have equal images.
This gives the inverse on that layer.
\end{proof}

Take a second interval $[C,D]$ of rank difference $s>0$, with
mark $F$. Write $E*F=E\cup\{|B|+j:j\in F\}$. For a word $u$ of
$r$ ones and $s$ twos and sets $I\subseteq[r-1]$, $J\subseteq[s-1]$,
start $D(u;I,J)$ with all descents of $u$. Also include $k$ if
$u_k=u_{k+1}=1$ and the number of ones through position $k$
belongs to $I$, or if $u_k=u_{k+1}=2$ and the corresponding count
of twos belongs to $J$.

\begin{proposition}\label{prop:splice}
If $|B|\in E$, then for each $S\subseteq[r+s-1]$,
\[
 h^{AC,BD}_S(E*F)\ \ge\
   \sum_{u,I,J:\ D(u;I,J)=S} h^{A,B}_I(E)\,h^{C,D}_J(F).
\]
There is equality if no paired type occurs in both $B$ and $D$.
Neutral letters may be shared.
\end{proposition}
\begin{proof}
First use disjoint alphabets for the two factors. Each intermediate
word splits uniquely into legal words in the two intervals, and
the rank increments add. Greedy matching takes place separately
in the factors. Projecting a face and suppressing repetitions
and endpoints gives two faces whose marks concatenate to the
original mark.

Here is the marked version of the direct product calculation
\cite[Proposition~4.4]{Ehr} and the fundamental shuffle rule
\cite[Theorem~4.1]{GZ}. For a face with ranks $T$, expand each
step, including the two end steps, into ones followed by twos,
with multiplicities equal to the two rank increments. This
gives precisely the words $u$ with descents contained in $T$.
The internal ranks of the projected faces are the positive,
nonfinal counts of each letter at the cuts in $T$.
Conversely these two faces and $u$ recover the original face
by reading both projections at those counts, including endpoints
as needed. Expand both projected flag $f$-numbers into sums of
flag $h$-numbers. A local rank between two successive occurrences
of the same letter is visible exactly when a cut separates them.
If the occurrences are not adjacent, a descent of $u$ already
separates them. Thus a term indexed by $u,I,J$ occurs precisely
when $D(u;I,J)\subseteq T$. Boolean inversion gives the displayed
sum as the marked flag $h$-number with disjoint alphabets.

Finally erase the tags distinguishing the two alphabets.
The mark at $|B|$ ensures that no piece in Lemma~\ref{lem:names}
meets both alphabets. This proves the inequality. When paired
types are disjoint one need tag only the neutral letters, giving
equality.
\end{proof}

\end{document}